\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{enumitem,graphicx}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={All orders of the triangular Apery transfer and its two quintic periods},pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\definecolor{mar}{HTML}{125C60}
\definecolor{tinta}{HTML}{132E3C}
\definecolor{ocre}{HTML}{894722}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\setlist{nosep,leftmargin=6mm}
\newcommand{\shuffle}{\mathbin{\mathrm{sh}}}
\definecolor{dpine}{RGB}{0,104,100}
\definecolor{dsea}{RGB}{35,84,154}
\definecolor{dink}{RGB}{20,49,69}
\definecolor{doak}{RGB}{162,85,19}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\nobreak\vskip .45em
  \noindent\hbox to\textwidth{\hfil\normalfont\small\itshape Research Manuscript\hfil}\par\nobreak}
\makeatother
\begin{document}
\title[All orders of the triangular transfer]{All orders of the triangular Ap\'ery transfer and its two quintic periods}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{26 December 2026}
\begin{abstract}
The triangular Apéry-like recurrence has two quintic corrections,
one multiplying the current term and one multiplying its predecessor.
We prove the exact arithmetic projection by reducing first jets of a finite sum, then determine both entries in characteristic zero. In the scaled transfer
the diagonal coefficient is $-2/9$ times the Kubota--Leopoldt value
$L_p(5,\omega_p^{-4})$, where $\omega_p$ is the Teichm\"uller character. The other coefficient involves two
antisymmetric double polylogarithms and a logarithmic correction
from degree four. The calculation gives a finite formula at every
order. Using the exact arithmetic projection of the triangular
sum, we compare two local solutions of an Appell system with the
recurrence pair. Inversion identifies the two Frobenius scalars
and the determinant fixes their common normalization. For every
prime $p\ge5$ and every positive tower height, the coefficient of
degree $m$ has an expression in level-three cyclotomic Coleman words
of weight $m$ and depth at most $m$. We also evaluate the diagonal
coefficient of degree seven and give a bounded-height exclusion
for a proposed rational multiplier in degree nine.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and results}
When an index is multiplied by a prime, a scalar supercongruence
gives a lower bound on the number of digits that survive. A more
precise question is what replaces the first digit that changes.
For the triangular Apéry-like sequence the cubic correction
multiplies the term itself and the quartic correction multiplies
its predecessor. If the latter coefficient acquires an extra
factor of the prime, two contributions of degree five can enter
the comparison. Their residues alone leave the next stages of
the tower undetermined.

The theory of Coleman integration \cite{Coleman,Besser} and the work of Furusho, Besser and Jafari on $p$-adic iterated integrals and regularization \cite{Fur,BF,FJ} give a language for the periods. Work on hypergeometric Frobenius structures \cite{Kedlaya,AH} explains why special values should occur. For the triangular recurrence an additional comparison is essential. The local solutions have scalar normalizations, and a change of either scalar can change a coefficient that we wish to read in the original recurrence. Inversion and the determinant provide two independent restrictions on these scalars.

We seek an exact formula in the original recurrence coordinates.
The difficulty already appears before one computes an iterated
integral. A local solution determines a direction, and multiplying
it by a scalar can change the very coefficient one wants to
measure. With two local solutions there are two such factors.
Inversion interchanges the two endpoints and relates the factors.
Only then can the known determinant, together with the value at
the origin, determine them both. This argument takes place at
the level of power series. It explains why a question about the
fifth degree leads to a formula at every order.

\subsection{The original coordinates}

The sequence considered here is the triangular row $(\zeta)$ of the
sporadic Ap\'ery-like recurrences. Set $a_0=1$, $a_1=3$ and
\[
 Q(y)=(2y+1)(9y(y+1)+3),\qquad
 (n+1)^3a_{n+1}=Q(n)a_n+27n^3a_{n-1}\quad(n\ge1).
\]
Thus $a_2=27$, $a_3=309$. For $n\ge1$ the state is
$(a_n,a_{n-1})^{\mathsf t}$. Its recurrence matrix is
\[
 L(y)=\begin{pmatrix}Q(y)/(y+1)^3&27y^3/(y+1)^3\\1&0\end{pmatrix}.
\]
For $n\ge0$ define $X_n(z)=(U_n(z),U_{n-1}(z))^{\mathsf t}$ by
$X_0(z)=(1,0)^{\mathsf t}$ and $X_{n+1}(z)=L(n+z)X_n(z)$.
We write $X$ for a formal argument and $X_n$ for these columns.
The first component of $X_n(0)$ is the holomorphic coefficient
$a_n$. The derivative $U'_n(0)$ gives the regular correction
in the logarithmic solution. The second component at zero,
$a_{n-1}$, plays a separate role. It is the input on which the
upper right entry of the transfer acts. We retain the shift until
the two solutions have been compared in these coordinates.

Fix a prime $p\ge5$. Normalize $v_p(p)=1$ and use the logarithm
$\log p=0$. Let $\psi$ be the primitive quadratic character modulo
three, $\chi=\psi(p)$, $c=-27$, and $\ell=\log c=3\log 3$.
The Teichm\"uller character is $\omega_p$. We use the convention
\[
 \mathfrak l_{p,j}=L_p(j,\omega_p^{1-j})
       =(1-p^{-j})\operatorname{Li}_j(1),\qquad j>1,
\]
where $\operatorname{Li}_j$ is the Coleman continuation of
$\sum_{n\ge1}z^n/n^j$, evaluated by its limiting value at one.
The evaluation is the classical one in \cite[Example 2.19]{Fur}.
For even $j$ this value at one is zero. For the twisted values
we take the interpolation convention
$L_p(1-k,\theta)=-(1-\nu(p)p^{k-1})B_{k,\nu}/k$
with $\nu$ the primitive character inducing $\theta\omega_p^{-k}$,
and $B_{k,\nu}$ its generalized Bernoulli number.

\paragraph{The arithmetic comparison.}
For clarity we record the identities whose normalization is at issue.
The unique recurrence transfer $T(X)$ constructed in
Lemma~\ref{all:bridgelemma} below
has entries in $\Q_p\langle X\rangle$ (the power series with
coefficients tending to zero), and
\begin{align}
 T(n)X_n(0)&=X_{pn}(0),&
 T(0)&=\operatorname{diag}(1,\chi),\notag\\
 T(X+1)L(X)&=L(pX+p-1)\cdots L(pX)T(X),&
 \det T(X)&=\chi e^{(p-1)\ell X}.\label{q:prior}
\end{align}
We include the arithmetic argument behind these identities
(cf.~\cite[Section~2]{II}). The differential system by itself
does not single out the two recurrence coordinates. First jets
of finite sums distinguish the additional coordinates produced
by polynomial reduction, even a coordinate invisible at every
integer without differentiation. Their elimination gives the
same two rows on both period columns. Independently, inversion
on the curve equates the two endpoint scalars. The determinant
in \eqref{q:prior} then fixes the common scalar up to its
constant term. Neither a finite quintic congruence nor a
numerical lift is used to derive the characteristic-zero identity.

For the two entries of the original upper row write
\[
 (A(z),B(z))=(1,0)T(z/p),\qquad
 A_m=[z^m]A(z),\quad B_m=[z^m]B(z).
\]
Set $\alpha=A_5$, $\delta_p=B_4$ and $\beta=B_5$.
The factor $p^{-5}$ in this convention is essential at five.
Choose $\xi^2-\xi+1=0$, write $\rho=\xi^2$ and $s_\xi=1-2\xi$.
A word has letters $\star,0,1,2$ representing, respectively,
$du/u$ and $du/(u-\rho^j)$ for $j=0,1,2$.
Let $I(w)$ be the iterated Coleman integral from zero to one
with outermost letter first, using local parameters $u,1-u$
and zero logarithmic constants. Let $\bar w$ exchange $1,2$
and leave the other letters fixed. Put
\[
 I^-(w)=\tfrac12(I(w)-I(\bar w)),\quad
 D_4=-3I^-(\star\star\star1),\quad
 D_5=-\tfrac92 I^-(\star\star1\star1)
            +\tfrac{21}4 I^-(\star\star1\star2).
\]
Each nonstar letter counts one unit of depth. Weight is the
number of letters, with weights and depths added on products.
These conventions describe an expression, without assuming
linear independence of the values.

\subsection{Main results}

The two entries separate the contributions of weights three and four. At weight five both entries contribute, so we give their coefficients in the same normalization.

\begin{introtheorem}[The quintic pair]\label{q:pair}
For every $p\ge5$ one has
\begin{align}
 A(z)&=1-\tfrac43\mathfrak l_{p,3}z^3
                 -\tfrac29\mathfrak l_{p,5}z^5+O(z^6),\notag\\
 B(z)&=\delta_p z^4+\beta z^5+O(z^6),\notag\\
 \delta_p&=\frac9{s_\xi}(\chi-p^{-4})D_4,\qquad
 {\displaystyle \beta=\frac9{s_\xi}(\chi-p^{-5})D_5
                      -\frac{\ell}{p}\delta_p.}\label{q:beta}
\end{align}
In particular $9\alpha+2\mathfrak l_{p,5}=0$ in $\Q_p$.
\end{introtheorem}
Changing $\xi$ to its inverse changes both signs in each quotient.
The leading correction in $B$ agrees with the evaluation
$\delta_p=(27\chi/2)L_p(4,\psi\omega_p^{-3})$ of
\cite{II}, which we also derive in Section~\ref{q:values}.
The two quintic answers have different
forms. The formula for $\beta$ has depth at most two. Theorem~\ref{q:seventh} also gives
$A_7=-401\mathfrak l_{p,7}/243$. The bound on the depth of $\beta$ need not be minimal.

\begin{introtheorem}[All orders and all heights]\label{q:all}
For every integer $h\ge1$, each entry of
$T(p^{h-1}X)\cdots T(X)$ in degree $m\ge0$ is a finite linear
combination over $\Q(\xi)$ of level-three words of weight $m$
and depth at most $m$. The coefficients are given by
Theorem~\ref{all:main}, Corollary~\ref{all:height} and
Section~\ref{q:three}. There are no undetermined local scalars,
changes of basis or period amplitudes in these formulas.
\end{introtheorem}

We give the argument for the whole matrix. The restriction to
$(\zeta)$ matters. Its triangular sum supplies both the particular
Appell connection and the involution that identifies the scalars.
The argument applies to any order in this row, including orders
at which $p$ divides the factorials. We work in characteristic
zero, without a bound on $m$ relative to $p$.
The Iwasawa inversion in \cite{VII} has a wider range of rows.
It does not supply the period calculation below.

\section*{Proof strategy and dependencies}
The two columns of the period matrix correspond to tangents at different roots. A local calculation at each root leaves one scalar on each column. Inversion relates the two scalars and the determinant determines their common normalization. This is why the matrix formula can be iterated before one knows any reduction identities for the resulting words.

The reductions are then useful for a different reason. They allow us to compare the original Taylor coefficients with the particular single values singled out by congruences. At degree five the two entries of the first row give different answers. Only the diagonal identity reduces immediately to a single untwisted value. The off-diagonal calculation retains a correction involving the degree-four coefficient.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.94cm,y=-1.86cm,
    box/.style={rounded corners=2.2pt,inner xsep=2pt,inner ysep=3pt,
     text width=4.18cm,minimum height=1.19cm,align=center,font=\footnotesize,
     line width=.6pt,draw=dpine,fill=dpine!6,text=dink},
    I/.style={box,draw=dsea,fill=dsea!5,dashed},
    R/.style={box,draw=dink,line width=1.1pt,fill=dpine!13},
    S/.style={box,draw=doak,fill=doak!9},
    arrow/.style={-{Stealth[length=1.8mm]},draw=dink,line width=.62pt}]
\node[I] (n1) at (0,0) {\textbf{Recurrence and moments}\\[-1pt]First jets};
\node[box] (n2) at (1,0) {\textbf{Appell comparison}\\[-1pt]Proposition~\ref{af:frob}};
\node[box] (n3) at (2,0) {\textbf{Inversion}\\[-1pt]Lemma~\ref{af:scalar}};
\node[box] (n4) at (0,1) {\textbf{Moment identification}\\[-1pt]Lemma~\ref{all:bridgelemma}};
\node[R] (n5) at (1,1) {\textbf{Normalized matrix}\\[-1pt]Theorem~\ref{all:main}};
\node[R] (n6) at (2,1) {\textbf{Every height}\\[-1pt]Corollary~\ref{all:height}};
\node[box] (n7) at (0,2) {\textbf{Products of words}\\[-1pt]Theorem~\ref{qm:shuffle}};
\node[box] (n8) at (1,2) {\textbf{Level three}\\[-1pt]Section~\ref{q:three}};
\node[R] (n9) at (2,2) {\textbf{Orders five and seven}\\[-1pt]Theorems~\ref{q:pair}, \ref{q:seventh}};
\draw[arrow] (n1) -- (n4);
\draw[arrow] (n2) -- (n3);
\draw[arrow] (n3) -- (n5);
\draw[arrow] (n2) -- (n5);
\draw[arrow] (n4) -- (n5);
\draw[arrow] (n5) -- (n6);
\draw[arrow] (n5) -- (n8);
\draw[arrow] (n7) -- (n8);
\draw[arrow] (n8) -- (n9);
\node[box] (n10) at (0,3) {\textbf{Diagonal height law}\\[-1pt]Cor.~\ref{q:heights}};
\node[box] (n11) at (1,3) {\textbf{Two series}\\[-1pt]Result~\ref{q:two}};
\node[S] (n12) at (2,3) {\textbf{Weight nine}\\[-1pt]Thm.~\ref{q:exclude}};
\draw[arrow] (n8) -- (n11);
\draw[arrow] (n9) -- (n12);
\draw[arrow] (n8.south west) -- (n10.north east);
\draw[arrow] (n11) -- (n12);
\end{tikzpicture}
\caption{Normalization precedes reduction in the algebra of words. The level-three calculation gives both the height law and the two-series description. The weight-nine test also uses the evaluated lower coefficients.}\label{route:VIII}\end{figure}

\section{An Appell system and its local Frobenius scalar}\label{af:sect}

We take $p\ge5$ and work coefficientwise in a formal variable $X$.
For the construction on a curve we extend scalars to
$K=\Q_p(\xi)$, where $\xi^2-\xi+1=0$. We use the logarithm
vanishing on roots of unity and on $p$. Write $(w)_m=\prod_{b=0}^{m-1}(w+b)$
for a rising factorial, including $(w)_0=1$.

\subsection{Separating the two summation directions}

Let $I=x\partial_x$, $J=y\partial_y$ in this section.
The Appell series
\[
 f_X(x,y)=
 \sum_{m,n\ge0}\frac{(-X)_m(-X)_n(-X)_{m+n}}{m!^2n!^2}\,x^my^n
\]
is $F_2(-X;-X,-X;1,1;x,y)$. For a nonnegative integer $X$ it
terminates. Multiplying $f_X(t,1/t)$ by $(1-t)^{-1-X}$ and
taking the constant coefficient selects $n\ge m$, with additional
factor $\binom{X+n-m}{n-m}$. This is exactly the triangular summand.
We never use the constant coefficient of the unrestricted bilateral
substitution at a formal $X$.

The differential system we need consists of
\begin{equation}\label{af:pde}
 I^2 F=x(I-X)(I+J-X)F,\qquad
 J^2 F=y(J-X)(I+J-X)F .
\end{equation}
Put $\Delta=1-x-y$ and write the state as
\[
 Y=(F,A,B,C)^{\mathsf t}
     =(F,IF/X,JF/X,IJF/X^2)^{\mathsf t}.
\]
The following linear forms on the state will be useful:
\[
 D_x=\frac{x}{1-x}(F-2A-B+C),\quad
 D_y=\frac{y}{1-y}(F-A-2B+C),\quad R=F-2A-2B+3C .
\]
The two matrices $U_x,U_y$ are defined by
\begin{equation}\label{af:mat}
 U_x Y=(A,D_x,C,D_x-xR/\Delta)^{\mathsf t},\qquad
 U_y Y=(B,C,D_y,D_y-yR/\Delta)^{\mathsf t}.
\end{equation}
Then $IY=XU_xY$ and $JY=XU_yY$. Indeed the equations
\eqref{af:pde} give $I A/X=D_x$ and $J B/X=D_y$.
For $V=IC/X$ and $W=JC/X$, differentiating those equations gives
\[
 (1-x)V-xW=x(-2C-D_y+B),\qquad
 (1-y)W-yV=y(-2C-D_x+A).
\]
Solving with determinant $\Delta$ gives the last entries of
\eqref{af:mat}. The inverse assertion follows by reading off the
first three entries.

\subsection{The digit operator before imposing the triangle}

Let $g$ be the factorial logarithm normalized by $g(0)=0$ and
\[
 g(z+1)-g(z)=\sum_{b=1}^{p-1}\log(1+pz/b).
\]
Equivalently sum each term of the logarithmic expansion from
$0$ to $z-1$ by the power sum polynomial.
For independent variables $a,l$ put
\begin{align*}
 \Lambda={}&3g(X)-2g(a)-2g(l)-g(X-a)-g(X-l)-g(X-a-l),\\
 H_{ij}(X,a,l)={}&
 \exp(\Lambda)
 \frac{(p(a-X))_i(p(l-X))_j(p(a+l-X))_{i+j}}
 {(1+pa)_i^2(1+pl)_j^2},\qquad 0\le i,j<p .
\end{align*}
No factor depending solely on $l-a$ occurs in this operator.
Write $\varphi(x,y)=(x^p,y^p)$. For any solution of
\eqref{af:mat} define
\begin{equation}\label{af:digit}
 \widehat F(x,y)=\sum_{i,j=0}^{p-1}x^iy^j
       \left(H_{ij}(X,I,J)F\right)(x^p,y^p).
\end{equation}
The derivatives act on the old variables before substitution,
with all coefficients of $H_{ij}$ on the left.

\begin{proposition}\label{af:frob}
The state $\widehat Y$ obtained from $\widehat F$ using parameter
$pX$ satisfies \eqref{af:mat} at parameter $pX$.
There is an invertible matrix $\mathcal D_X(x,y)$ with
\[
 \widehat Y=\mathcal D_X(x,y)Y(x^p,y^p),\qquad
 \mathcal D_0=1_4 .
\]
Its entries are formal series in $X$ with overconvergent coefficients
off the divisors of $xy(1-x)(1-y)\Delta$ and at finite distance from
infinity. If $\Pi$ interchanges the second and third coordinates,
then $\mathcal D_X(y,x)=\Pi\mathcal D_X(x,y)\Pi$.
\end{proposition}

\begin{proof}
Here overconvergence means extension to some strict neighborhood of
the good reduction domain, allowed to depend on the coefficient of
$X$. We give the estimates since the multiplier includes infinitely
many differentiations. The coefficient of $z^d$ in $g$ for $d\ge1$
is
\[
 \frac{1}{d}\sum_{m\ge\max(1,d-1)}
 \frac{(-1)^{m-1}p^m}{m}\Big(\sum_{b=1}^{p-1} b^{-m}\Big)
 \binom{m}{d-1} B_{m+1-d},
\]
where $B_j$ are Bernoulli numbers with $B_1=-1/2$.
The linear term cancels in $\Lambda$, and $g$ is odd by the
symmetry of its increment under $z\mapsto-1-z$.
For $d\ge3$ use
$\binom{m}{d-1}/m=\binom{m-1}{d-2}/(d-1)$.
Since $v_p(B_j)\ge-1$, the valuation is at least
$d-1-v_p(d(d-1))$ for $m=d-1$ and also for $m\ge d$.
Thus each homogeneous part of degree $d\ge3$ has valuation
at least $d/2$ for $p\ge5$.
Indeed only one of $d,d-1$ is divisible by $p$, and
$\lfloor\log_5 d\rfloor\le d/2-1$ for $d\ge3$.
The exponential loses at most $d/(3(p-1))$ in degree $d$ since
each factor has degree at least three. The finite rising products
have coefficients of degree $d$ divisible by $p^d$, as do the
expansions of the reciprocal denominators whose constant terms
are units. Consequently the degree $d$ coefficients of every
$H_{ij}$ have valuation at least $d/3$.

Applying $I$ or $J$ to a row times $Y$ differentiates the row and
adds its product with $XU_x$ or $XU_y$. The resulting entries after
$d$ steps are integral polynomials of degree $O(d+1)$ in $X,x,y$ and
$(1-x)^{-1},(1-y)^{-1},\Delta^{-1}$. This follows by adjoining these
inverse generators first and observing that one derivative increases
degree by a bounded amount. The valuation bound just proved gives
convergence on a strict neighborhood, also after $\varphi$ since
$\Delta\circ\varphi\equiv\Delta^p\bmod p$ and similarly for $1-x,1-y$.
One may take the inverse generators bounded by $p^\epsilon$ and
$|x|,|y|\le p^\epsilon$ for sufficiently small $\epsilon>0$.
The same estimate applies after the two further differentiations
defining $\widehat Y$.

For divisibility in $X$, the row $I^m J^n F$ in this basis is
$O(X^2)$ when $m+n\ge2$, by \eqref{af:mat}. It is $O(X)$ for
$m+n=1$. In the aligned summand $H_{00}-1$ has total order at
least three, and every other summand starts in degree at least two.
Hence the first row of $\mathcal D_X$ is $(1,0,0,0)+O(X^2)$.
Modulo $X^3$, the part of order two on the right of \eqref{af:digit}
is a sum of rows depending only on $x$ or only on $y$ when
expressed against $Y\circ\varphi$. To see this, for $i>0,j=0$
the operator contains the factor $(I-X)(I+J-X)$.
Its action on $F$ is $X^2(F-2A-B+C)/(1-x)$.
Further derivatives modulo $X^3$ act on the rational row alone.
The opposite axis follows by symmetry. When $i,j>0$ the additional
factor $J-X$ makes the result $O(X^3)$.
For $H_{00}-1$ the only terms of total degree at least three that
could contribute modulo $X^3$ are pure differential monomials of
degree at least three. A mixed such monomial is $O(X^3)$ by
$IJF=X^2 C$. The unmixed ones have single-variable rows modulo
$X^3$ by $I^2 F=X^2 D_x$ and $J^2 F=X^2 D_y$.
It follows that $IJ(\widehat F-F\circ\varphi)=O(X^3)$, and both
single derivatives of this difference are $O(X^2)$. The divisions
by $pX$ and $(pX)^2$ therefore give $\mathcal D_0=1_4$ as asserted.

It remains to establish horizontality. Work in the algebra
$K((X))[a,l]/(a^2,l^2)$ and put
\[
 f_{X;a,l}=x^a y^l\sum_{m,n\ge0}
 \frac{(a-X)_m(l-X)_n(a+l-X)_{m+n}}{(1+a)_m^2(1+l)_n^2}
 x^m y^n ,
\]
where $x^a=1+a\log x$ and similarly for $y^l$.
Comparing consecutive coefficients proves \eqref{af:pde}. On the two missing boundaries the factors are $a^2,l^2$.
The four coefficients of $1,a,l,al$ give a fundamental matrix.
After removing the common invertible logarithmic factor, its
constant coefficient in $x,y$ is diagonal with entries
$1,X^{-1},X^{-1},X^{-2}$. One can work formally at the origin.
For analytic convergence, at any fixed order the interior
coefficients have at most polynomial growth in the indices.
Indeed the factorial quotient from the three rising factors
away from their initial terms is
$\binom{m+n}{m}/(mn(m+n))$ for $mn>0$. The remaining factors
at fixed degree are sums of products of a bounded number of
reciprocals of integers at most $m+n$. Their $p$-adic norms have
polynomial bounds. On the axes the corresponding factorial
quotient is $1/m^2$ or $1/n^2$.

Let $c_{mn}(X;a,l)$ denote the coefficient before the monomial in
this last series. The exact block identity is
\[
 c_{pm+i,pn+j}(pX;pa,pl)
 =
 \exp(-\Lambda(X,a,l))\,
 H_{ij}(X,a+m,l+n)c_{mn}(X;a,l).
\]
Indeed, split each rising product of length a multiple of $p$
into the multiples of $p$ and the other factors. For example the
unit factors in $(p(a-X))_{pm}$ give
$((p-1)!)^m\exp(g(a-X+m)-g(a-X))$.
For $(1+pa)_{pm}$ they give
$((p-1)!)^m\exp(g(a+m)-g(a))$.
The powers of $(p-1)!$ and $p$ cancel, and oddness gives the
stated exponent. Shifting by $i,j$ gives the remaining finite
products without dropping any multiples of $p$ in the numerator.
Thus \eqref{af:digit} sends the four logarithmic solutions to the
coefficients of $\exp(\Lambda(X,a,l)) f_{pX;pa,pl}$.
They solve the target system. The resulting identities between
matrix entries hold on the whole good domain by uniqueness:
the entries are overconvergent, and on the polydisc at the origin
their Taylor expansions are exactly those just computed. One can
first omit the exclusions of $x=0,y=0$ for the matrix entries, which
are regular there. Explicitly, the bounded integral model has
generators $x,y,(1-x)^{-1},(1-y)^{-1},\Delta^{-1}$ and
reduces to the corresponding localization of a polynomial ring.
Its expansion at the origin is injective modulo $p$, because the
denominators have constant term one. A nonzero entry can be
scaled to have nonzero reduction, so cannot have zero expansion.
This applies coefficientwise, and restriction of an
overconvergent function to the good domain is injective.
This proves horizontality and also verifies
integrability of \eqref{af:mat}. Finally \eqref{af:digit} and the
state definition are equivariant under simultaneously swapping
$x,y$ and $a,l$, which proves the claimed symmetry.
\end{proof}

\subsection{Endpoint normalization}

On the curve $x=t,\ y=t^{-1}$ set
\[
 q=\Delta(t,t^{-1})=1-t-t^{-1},\qquad
 W_X(t)=(1-t)^{-X},\qquad Z_X=W_XY .
\]
We define powers formally using the specified logarithm.
Write $\theta=t\,d/dt$.
Then
\[
 \theta Z_X=X\left(U_x-U_y+\frac{t}{1-t}1_4\right)Z_X .
\]
The matrix on the curve for this twisted state is
\begin{equation}\label{af:twist}
 \mathcal D_X^W(t)=
  \left(\frac{1-t^p}{(1-t)^p}\right)^X
      \mathcal D_X(t,t^{-1}).
\end{equation}
The scalar uses the ordinary logarithm of a unit congruent to one
on the good domain, hence has overconvergent coefficients.
For $\eta=\xi,\xi^{-1}$ write $Z_{X,\eta}$ for the local solution
normalized by
\[
 Z_{X,\eta}=q^{3X}(e_4+O(q)),\qquad e_4=(0,0,0,1)^{\mathsf t}.
\]
Here the factor after $q^{3X}$ is a power series in $q$.
The two branches of the parameter $q$ are always specified by $\eta$.

\begin{lemma}\label{af:scalar}
There is a \emph{single} scalar $\lambda(X)\in 1+X\Q_p[[X]]$ such that
for either endpoint, on its outer annulus,
\begin{equation}\label{af:localidentity}
 \mathcal D_X^W(t) Z_{X,\eta^p}(t^p)
       =\lambda(X) Z_{pX,\eta}(t).
\end{equation}
\end{lemma}

\begin{proof}
First omit the twist. At $\eta$ the local coordinate $q$ has
unit derivative, because $p\ge5$ and $\eta,\eta^{-1}$ are distinct
modulo $p$. From \eqref{af:mat} the residue of the connection
divided by $X$ is
\[
 N=e_4(1,-2,-2,3), \qquad N^2=3N .
\]
In fact the singular term of the last entry of $dY/X$ is
$-R(dx+dy)/\Delta=R\,d\log\Delta$.
Thus the fundamental matrix has the form
$H_{X,\eta}(q)q^{XN}$ with $H_{X,\eta}(0)=1_4$.
For detail, write the differential matrix as
$X(N+\sum_{j\ge1}U_j q^j)d\log q$.
For $n\ge1$ the coefficient of $q^n$ is determined by
\[
 (n-X\operatorname{ad}N)H_n=X\sum_{j=1}^n U_j H_{n-j},
 \qquad (\operatorname{ad}N)B=NB-BN .
\]
The inverse is a geometric series in $X$. At every fixed degree
in $X$ the coefficients converge on $|q|_p<1$. One can induct
on this degree, multiplying analytic series and taking the
primitive of a series of zero constant term against $dq/q$.
The division by $n$ does not decrease the open radius.
In particular $H_{X,\eta}(q)q^{3X}e_4$ is the unique local
solution with the stated leading vector before twisting.

Let $q'=1-t^p-t^{-p}$. On the outer annulus at $\eta$,
$q'/q^p$ is a unit close to one, since $q'\equiv q^p\bmod p$,
and $t^p$ lies in the disc at $\eta^p$. More precisely, $t$ and
$t^{-1}$ are integral series in $q$ here. Thus
$|q'/q^p-1|_p\le p^{-1}|q|_p^{-p}<1$ on
$p^{-1/p}<|q|_p<1$. At each finite order in $X$ increase the
inner radius if needed for the finitely many overconvergent
coefficients. No estimate at the zeros of $q'$ inside the disc
is required. Form the Laurent matrix
\[
 L=H_{pX,\eta}(q)^{-1}\mathcal D_X(t,t^{-1})
    H_{X,\eta^p}(q')\left(\frac{q'}{q^p}\right)^{XN}.
\]
All factors have log-free Laurent coefficients there, using the
convergent logarithm of the quotient in the last factor.
By horizontality $q\,dL/dq=pX[N,L]$. The coefficient $L_n$ of
$q^n$ for $n\ne0$ satisfies
$(n-pX\operatorname{ad}N)L_n=0$, whence $L_n=0$ since this
operator is invertible over $K[[X]]$. The constant coefficient
commutes with $N$ and acts on its one-dimensional $3$-eigenspace
by a unit $\lambda_\eta(X)$ with constant term one.
This proves the untwisted assertion on the annulus, including
the logarithmic factors.

For the comparison of the two endpoints use $t\mapsto t^{-1}$.
It fixes $q,q'$, commutes with $t\mapsto t^p$ and interchanges the
two branches. It conjugates the untwisted differential system
and the matrix $\mathcal D_X$ by $\Pi$. The recursion for $H_n$
is unique, so it conjugates $L$ by $\Pi$ as well. Since
$\Pi e_4=e_4$, one has $\lambda_\xi=\lambda_{\xi^{-1}}$.
The common series has coefficients in $\Q_p$ by Galois symmetry.
Finally $1-\eta=\eta^{-1}$ is a root of unity, so
$W_X(\eta)=1$. Multiplying the untwisted local solutions by $W_X$
preserves their normalizations and changes the matrix exactly by
the factor in \eqref{af:twist}. This proves \eqref{af:localidentity}.
\end{proof}

\section{A finite period formula at every order for the triangular row}
\label{all:sec}
The two local solutions now have a common Frobenius scalar. To
read off a recurrence coefficient we must express their values at
the other endpoint in the same two coordinates as the arithmetic
transfer. We therefore form a matrix with one column for each
starting tangent. The determinant has nonzero constant term. This
will allow us to solve for the transfer by a matrix inverse and
a scalar square root whose sign is fixed at the origin.

Keep the notation of Section~\ref{af:sect}. Put
$\mathcal S=\{0,1,\xi,\xi^{-1}\}$, and take the parameter $t$ at zero
and $q=1-t-t^{-1}$ at either $\eta\in\{\xi,\xi^{-1}\}$.
The choices of parameters specify the tangential endpoints.
Use $e_j$ for the four standard columns and write
\[
 D=(1,-2,-1,1),\quad
 N(t)=U_x(t,t^{-1})-U_y(t,t^{-1})+\frac{t}{1-t}1_4,\quad
 \mathcal N=N(t)\frac{dt}{t}.
\]
Define a two by four matrix of forms by
\begin{equation}\label{all:forms}
 \Omega=\begin{pmatrix}e_1^{\mathsf t}\\
 (e_1^{\mathsf t}-4e_2^{\mathsf t}+2D N(t))/3\end{pmatrix}
 \frac{dt}{t(1-t)}.
\end{equation}
Both matrices have simple poles only, on $\mathcal S\cup\{\infty\}$.
For the only possible double pole, direct substitution in
\eqref{af:mat} gives $D\operatorname{Res}_{1}\mathcal N=0$.
At infinity $N(t)$ is bounded.
Define $N_i,\Omega_i$ by taking residues at $i\in\mathcal S$, so that
$\mathcal N=\sum N_i\omega_i$, $\Omega=\sum\Omega_i\omega_i$ with
$\omega_i=dt/(t-i)$. In particular
\[
 N_0=\begin{pmatrix}
 0&1&-1&0\\0&0&0&-1\\1&-1&-2&2\\0&1&0&-2
 \end{pmatrix},\qquad
 N_\eta=e_4(1,-2,-2,3).
\]
The characteristic polynomial of $N_0$ is $(u+1)^4$.

For a word $i_1\ldots i_m$ in $\mathcal S$ write
$[i_1\ldots i_m]_\eta$ for the tangential Coleman integral from
$\eta$ to zero, with the outermost form $\omega_{i_1}$.
More precisely, start with the function $1$ for the empty word,
then take the primitive of $\omega_{i_1}$ times the function of
the suffix, with logarithmic constant term zero at $\eta$.
Take the logarithmic constant term at zero at the end. We use the
usual Coleman rules of uniqueness of continuation, existence of
primitives for successive integrations on the punctured line,
and pullback, as in \cite[Corollary~4.13 and Theorem~4.15]{Besser}
and \cite[Section~4]{BF}. All uses are at a fixed finite order
in $X$. At a given truncation the connection $d-X\mathcal N$
is unipotent, since multiplication by $X$ raises the filtration
by powers of $X$. The Frobenius substitution here is a map of
strict neighborhoods after shrinking. Indeed it takes the
complement of the removed residue classes into itself, and at
each deleted point its local parameter pulls back on an outer
annulus to a $p$th power times a unit close to one. At $1$ this
follows from $1-t^p\equiv(1-t)^p\bmod p$, at the two roots
from Lemma~\ref{af:scalar}, and at zero and infinity it is exact.

For each $\eta$ define a column $K_\eta(X)$ by
\begin{align}
 K_{\eta,0}&=(3,(1-2\eta)/3)^{\mathsf t},\notag\\
 K_{\eta,m}&=\sum_{i_1,\ldots,i_m\in\mathcal S}
  (\Omega_0N_0^{-1}N_{i_1}-\Omega_{i_1})
   N_{i_2}\cdots N_{i_m}e_4\,[i_1\ldots i_m]_\eta,
    \qquad m\ge1,\label{all:words}\\
 K_\eta(X)&=\sum_{m\ge0}K_{\eta,m}X^m,\qquad
 \mathcal K(X)=(K_\xi(X),K_{\xi^{-1}}(X)).\notag
\end{align}
Let $P_p$ be the identity matrix of size two for $p\equiv1\bmod3$
and the transposition matrix for $p\equiv2\bmod3$. Set
$c=-27$ and $\chi=\det P_p$. Let $T(X)$ denote the triangular
transfer in the original two adjacent recurrence coordinates,
characterized by \eqref{q:prior} before rescaling its argument.

\begin{theorem}\label{all:main}
For every $p\ge5$ the following identity holds in $K[[X]]$,
where the square root is the one with constant term one.
\begin{equation}\label{all:boxed}
 T(X)=
 \left(\exp\big(X\log(c^{p-1})\big)
       \frac{\det\mathcal K(X)}{\det\mathcal K(pX)}\right)^{1/2}
 \mathcal K(pX)P_p\,\mathcal K(X)^{-1}.
\end{equation}
In particular $[z^m]T(z/p)$ is a finite expression of weight $m$
using the alphabet $\mathcal S$ and the weight-one logarithm
$\log(c^{p-1})$. Here the weight is length, added in products.
With depth counted by nonzero letters and one for each logarithm,
the total depth is at most $m$. This is a bound for an explicit
expression and makes no assertion of minimality. The first letter
zero has zero coefficient in \eqref{all:words}.
\end{theorem}

\subsection{A regularization that kills exact forms}

This proof uses two different endpoint operations. The word formula
uses ordinary tangential constants. To implement summation by parts
we need a second operation that preserves the formal exponents.
We specify it and compare the two.

Continue $Z_{X,\eta}$ of Section~\ref{af:sect} by
$dZ_{X,\eta}=X\mathcal N Z_{X,\eta}$. Its iterated integrals have
initial tangential column $e_4$ at $\eta$. This gives the required
germ since the residue acts on $e_4$ by $3$, with the regular factor
uniquely determined by the recursion of Lemma~\ref{af:scalar}.
At zero it has the form
\[
 H_0(t,X)t^{XN_0}G_\eta(X),\qquad H_0(0,X)=1_4.
\]
The same recursion constructs $H_0$ with analytic coefficients on
$|t|_p<1$. The constant column $G_\eta$ is the tangential value at
zero. In particular its constant term in $X$ is $e_4$.

Consider a row of overconvergent one-forms times $Z_{X,\eta}$,
allowing formal Laurent series in $X$ with a finite lower bound.
On each endpoint annulus, in the indicated local parameter $v$,
the resulting differential is of the form
\begin{equation}\label{all:exponents}
 v^{bX}\sum_{n\in\mathbb Z}v^n
 \sum_{k=0}^{3}h_{n,k}(X)(\log v)^k\,d\log v.
\end{equation}
At zero $b=-1$ by $(N_0+1_4)^4=0$. At $\eta$ one has $b=3$ and
only $k=0$ is needed. For pullback by $s=t^p$ replace $b$ by $pb$
and the source endpoint by $\eta^p$. Indeed the local parameter
at that endpoint pulls back to $q^p$ times a log-free unit close
to one on the outer annulus, as in Lemma~\ref{af:scalar}.
All coefficients are read in $K((X))$.

The \emph{local primitive with the same exponent} is obtained by
replacing the polynomial in $L=\log v$ at each $n$ by its image under
\[
 (n+bX+\partial_L)^{-1}
   =\sum_{j=0}^3\frac{(-\partial_L)^j}{(n+bX)^{j+1}}
\]
and removing $d\log v$. This is valid also for $n=0$ because $b\ne0$.
For fixed $X$-degree these divisions for $n\ne0$ cost at most a fixed
power of $|n|_p^{-1}$, so they preserve convergence on every smaller
annulus. At $n=0$ the loss of $X$-order is bounded by four.
The primitive is unique in this class. In fact the same operator
has zero kernel on polynomials of degree at most three, including at
$n=0$. Formal exponentials here are expanded coefficientwise in $X$.
Multiplication by $v^{-bX}$ recovers the polynomial uniquely.

Take a Coleman primitive and adjust its additive constant to agree
with this local primitive at zero. At $\eta$ its difference from the
specified local primitive is constant. Denote that difference by
$\mathcal I_\eta$ applied to the differential, oriented from zero to
$\eta$. In particular, the differential of a row times $Z_{X,\eta}$
has $\mathcal I_\eta=0$ whenever the row is overconvergent. The same
holds with the pullback column or the column at $pX$. Uniqueness
gives the exact change of variables
\begin{equation}\label{all:change}
 \mathcal I_\eta\big((s=t^p)^*\omega\big)
        =\mathcal I_{\eta^p}(\omega).
\end{equation}
The pulled back local primitive has the required exponent at both
ends. This argument works on the outer annuli even though the
preimages of a puncture inside its residue disc may be distinct.

For a logarithmic matrix of forms $\Theta$ with residues $\Theta_i$,
the constant terms of the two specified local primitives are
$\Theta_0(XN_0)^{-1}G_\eta$ and $\Theta_\eta e_4/(3X)$,
respectively. Indeed only the constant coefficient of the analytic
factor multiplying the local exponent contributes. Hence
\begin{equation}\label{all:cost}
 X\mathcal I_\eta(\Theta Z_{X,\eta})=
 \Theta_0N_0^{-1}G_\eta-\tfrac13\Theta_\eta e_4
    -X\int_\eta^0\Theta Z_{X,\eta},
\end{equation}
where the last integral uses ordinary tangential constants.
For $\Theta=\Omega$ we have $N_0^{-1}e_4=(3,1,1,0)^{\mathsf t}$,
$\Omega_0N_0^{-1}e_4=(3,1/3)^{\mathsf t}$ and
$\Omega_\eta e_4=(0,2\eta)^{\mathsf t}$, using
$(1-\eta)^{-1}=\eta$. Expanding $G_\eta$ and the last integral
by successive integration now proves
\begin{equation}\label{all:IK}
 X\mathcal I_\eta(\Omega Z_{X,\eta})=K_\eta(X).
\end{equation}

\subsection{Summation identities for the two period columns}

We specify how the two partial differentiations are used on the
curve. Write $F_\eta$ for the first component of $W_X^{-1}Z_{X,\eta}$.
For a polynomial $P(a,l)$ let $P^\sharp F_\eta$ stand for
$P(I,J)F$ expressed as a row against $Y$ by \eqref{af:mat}, and
then evaluated at $x=t,y=t^{-1}$ and $Y=W_X^{-1}Z_{X,\eta}$.
In particular
\[
 \theta(P^\sharp F_\eta)=((a-l)P)^\sharp F_\eta .
\]
This follows from the flat system by the chain rule.
For the formal summation symbol of \cite{II} write $\mathfrak j$
to distinguish it from the differential operator $J$. Put
$w_X=W_X/(1-t)$. Define
\begin{equation}\label{all:mom}
 \Phi_{\eta,X}(P+\mathfrak j Q)=
 \mathcal I_\eta\big((w_X P^\sharp F_\eta+
                      W_X Q^\sharp F_\eta)d\log t\big).
\end{equation}
Every differential here is a rational row times $Z_{X,\eta}$.
In this notation $1-\mathfrak j$ changes $w_X$ into $tw_X$.

We verify the polynomial relations also used in
\cite[Section~2]{II}. First, integration by parts transfers $l-a$
to $\theta$ on the weight. Since $\theta W_X=Xtw_X$, it gives
\[
 \Phi_{\eta,X}\big(((l-a)\mathfrak j-X(1-\mathfrak j))P\big)=0.
\]
Next apply $P(I,J)$ to \eqref{af:pde}. Moving it past $x$ or $y$
shifts its first or second variable by one. The factors $x=t$,
$y=t^{-1}$ then give the two relations
\begin{align*}
 \Phi_{\eta,X}\big(
 (X-a)(X-a-l)(1-\mathfrak j)P(a+1,l)-a^2P(a,l)\big)&=0,\\
 \Phi_{\eta,X}\big(
 (X-l)(X-a-l)P(a,l+1)-l^2(1-\mathfrak j)P(a,l)\big)&=0 .
\end{align*}
The second uses the second equation of \eqref{af:pde} with weight
$tw_X$. Thus all the polynomial identities of that reduction apply.

The multiplier for the adjacent recurrence entry is
\[
 E_X(a)=\frac13\left(1-\frac{4a}{X}-\frac{2a^2}{X^3}\right).
\]
In the second-order term, $I^2F=X^2tD Y/(1-t)$.
The differential for this term before its factor $-2/(3X)$
is $D Z_{X,\eta}\,d(1/(1-t))$. Subtracting an exact derivative
transfers differentiation to $Z_{X,\eta}$ and cancels $1/X$.
This gives precisely the second row of \eqref{all:forms}.
Consequently
\begin{equation}\label{all:two}
 X\binom{\Phi_{\eta,X}(1)}{\Phi_{\eta,X}(E_X(a))}
          =K_\eta(X).
\end{equation}

We record why these rules extend to convergent digit operators.
A series with coefficients of total degree $d$ in $X,a,l$ of
valuation at least $\epsilon d-O(1)$, $\epsilon>0$, gives an
overconvergent row after applying $\sharp$, since successive
differentiations in \eqref{af:mat} increase rational degree by
$O(1)$ and have integral coefficients. The same estimate applies to
successive derivatives of $w_X$ or $W_X$ after removal of the factor
$W_X$. Integration by parts through a $d$th power uses at most $d$
products of such derivatives with total differentiation order
$d-1$. The resulting exact primitives therefore converge as rows
on a sufficiently small strict neighborhood. In particular one may
transfer an entire series in $l-a$ to the weight before applying
$\mathcal I_\eta$.

For clarity about infinite reductions, on the punctured line with
these separated punctures one can also compute $\mathcal I_\eta$
continuously in the row. Here are details. For a rational form
with poles in $\mathcal S\cup\{\infty\}$, separate its simple
finite poles and write the rest as $dh$, taking the rational
primitive with zero constant polynomial term. Partial fractions
of integral rational forms in the generators $t,(t-i)^{-1}$
have integral coefficients since all differences of distinct
finite punctures are units. In rational degree $d$ the primitive
costs at most $\lfloor\log_p(d+1)\rfloor$ digits, by termwise
integration of the polynomial and the higher poles.
Subtracting $d(hZ_{X,\eta})$ replaces the remainder by
$-Xh\mathcal N Z_{X,\eta}$. Iterate to any fixed degree in $X$.
At each step pole orders and polynomial degrees grow by at most
a fixed additive constant, so any fixed number of steps preserves
a linear valuation bound with a possibly smaller positive slope.
These decompositions sum to identities of overconvergent rows.
To justify stopping, the local primitive construction loses at
most four powers of $X$ and ordinary Coleman integration is
coefficientwise. Thus for a given output degree one need continue
only four degrees beyond it. Formula \eqref{all:cost} on the
remaining simple poles proves the asserted continuity.
In particular an infinite sum of moment values for these rows
has the same value as the moment of the summed row.

\subsection{Passage through the last binomial}

Put $s=t^p$. The next step uses a projection to terms whose exponent
is divisible by $p$. We prove that the complementary terms integrate
to zero, which is essential when applying a digit identity to
Coleman solutions instead of polynomials.

For $-p<d<p$ let $L_d(t)=t^{-d}w_{pX}(t)/W_X(s)$. This is a
log-free overconvergent function coefficientwise in $X$, by
\eqref{af:twist}. There is a decomposition
\[
 L_d(t)=\sum_{r=0}^{p-1}t^r L_{d,r}(s).
\]
To see it directly, factor out
$((1-s)/(1-t)^p)^X$ and use
$(1-t)^{-1}=(1+t+\cdots+t^{p-1})/(1-s)$.
The quotient inside the power is $(1+pB)^{-1}$, with
$B=((1-t)^p-(1-s))/(p(1-s))$. Expand using the binomial series,
then collect monomials by residues of their exponents. In degree
$j$ in $B$, the factor $p^j$ loses at most $v_p(j!)$ digits.
The degrees in $s,s^{-1},(1-s)^{-1}$ grow only linearly in $j$.
This proves the asserted decomposition with overconvergent
coefficients. The component $r=0$ is obtained by keeping the
exponents divisible by $p$ in the Laurent expansion at zero.

Let $B(s)$ now be any overconvergent row with formal Laurent
dependence on $X$ bounded below. If $1\le r<p$, the form
\[
 t^r B(s)Z_{X,\eta^p}(s)\,d\log t
\]
is exact with primitive $t^r H(s)Z_{X,\eta^p}(s)$, where
\[
 \nabla H=s\,dH/ds+XH N(s),\qquad
 H=\frac1r\sum_{j\ge0}(-p/r)^j\nabla^j B.
\]
Indeed $(r+p\nabla)H=B$. At each fixed $X$-degree the derivatives
of integral rational generators have bounded increase in degree.
The factor $p^j$ gives convergence after shrinking the strict
neighborhood. More explicitly, on the algebra with generators
$s,(s-i)^{-1}$ bounded by $p^\epsilon$ the differentiation and
matrix multiplication operators have norm at most $p^{C\epsilon}$
for some fixed $C$, by the product rule on monomials.
Choose $\epsilon$ with $C\epsilon<1$, small enough also for the
finitely many coefficients of $B$ in use. This proves exactness
in the required class. The primitive has the prescribed endpoint
exponents, so its differential has zero $\mathcal I_\eta$.

We compute the remaining term. In one variable $u$ put
\[
 G_X(u)=\exp\big(g(X+u)-g(X)-g(u)\big),
\quad
 b_d(X,u)=
 \begin{cases}
 \displaystyle\prod_{j=1}^{d}\frac{p(X+u)+j}{pu+j},&d\ge0,\\[4pt]
 \displaystyle\prod_{j=1}^{-d-1}\frac{pu-j}{p(X+u)-j},&d<0 .
 \end{cases}
\]
Write $\vartheta=s\,d/ds$. Then
\begin{equation}\label{all:last}
 L_{d,0}(s) W_X(s)=
 G_X(\vartheta)b_d(X,\vartheta)
 \begin{cases}
 w_X(s),&d\ge0,\\
 w_X(s)-W_X(s),&d<0.
 \end{cases}
\end{equation}
In fact $[s^n]w_X(s)=\binom{X+n}n=:c_n(X)$ and
$[s^n]W_X(s)=Xc_n(X)/(X+n)$, with the latter interpreted as
one at $n=0$. The left side of \eqref{all:last} selects
$c_{pn+d}(pX)$, set to zero at negative indices. Splitting the
factorials into their unit and nonunit parts gives
$c_{pn}(pX)=G_X(n)c_n(X)$, first for nonnegative integral $X$
and then as restricted series. Shifting by $d\ge0$ multiplies by
$b_d(X,n)$. Shifting down across $pn$ first gives $n/(X+n)$,
then the remaining product for $d<0$. This proves the identity
at zero, including the missing term at $n=0$. Upon dividing by
$W_X$, both sides are overconvergent, by the estimates for $g$
in Proposition~\ref{af:frob} with the same linear cancellation
in $G_X$. The identity thus continues to the required domain.

\subsection{Why the scalar transfer acts on these formal moments}
\label{all:bridge}

For a polynomial $P(a,l)$ allowing Laurent coefficients in $X$,
put
\begin{align*}
 \mathcal B_d(X,a,l)&=b_d(X,l-a)
 \begin{cases}1,&d\ge0,\\1-\mathfrak j,&d<0,\end{cases}\\
 \mathcal P(P)&=\sum_{i,j=0}^{p-1}
  H_{ij}(X,a,l)\,G_X(l-a)\,
  \mathcal B_{j-i}(X,a,l)\,P(pa+i,pl+j).
\end{align*}
Here $H_{ij}$ is the multiplier in \eqref{af:digit}.
For $P=1$ and $P=E_{pX}(a)$ these are the two digit multipliers
of \cite[Section~2]{II}. The exponential is the product of
$\exp\Lambda$ from the square and $G_X(l-a)$ from the last
binomial. The signs from the rising factors cancel since their
total length is $2(i+j)$.

\begin{lemma}\label{all:bridgelemma}
There is a unique matrix $T\in M_2(\Q_p\langle X\rangle)$
with $T(n)X_n(0)=X_{pn}(0)$ at every positive integer $n$.
It satisfies \eqref{q:prior} and the reflection formula
\[
 T(X)=\chi a_c(X)J_cT(-X)J_c^{-1},\qquad
 a_c(X)=e^{(p-1)\ell X},\qquad
 J_c=\begin{pmatrix}0&1\\1/c&0\end{pmatrix}.
\]
On each of the two formal columns one has
\[
 \binom{\Phi_{\eta,X}(\mathcal P(1))}
       {\Phi_{\eta,X}(\mathcal P(E_{pX}))}
 =T(X)\binom{\Phi_{\eta,X}(1)}{\Phi_{\eta,X}(E_X)} .
\]
\end{lemma}
\begin{proof}
The point is to identify two \emph{rows} before applying
$\Phi_{\eta,X}$. We give the argument using first jets. Write
$\mathcal D_a P,\mathcal D_l P$ for the two expressions inside
$\Phi_{\eta,X}$ in the difference relations after \eqref{all:mom}.

\smallskip\noindent\emph{Reduction and its cost.}
Work with formal multipliers modulo the three linear summation
relations verified after \eqref{all:mom}. In this quotient the
representatives for the six coordinates, in the order used here,
are the entries of
\[
 \mathcal V=\left(1,E_X(a),\mathfrak j,a/X,l/X,
        (l+(a-X)\mathfrak j)/X\right)^{\mathsf t}.
\]
The polynomial reduction uses just the three relations. In detail,
first replace $l\mathfrak j$ by
$a\mathfrak j+X(1-\mathfrak j)$. In degree $d\ge2$ in $a,l$
the two difference relations on a homogeneous $P$ of degree $d-2$
have leading parts
$alP-2a^2\mathfrak j P(a,a)$ and $alP+a^2\mathfrak j P(a,a)$.
Thus one eliminates $a^d\mathfrak j$ and all mixed monomials.
Subtracting the two difference relations on
$(a-l)a^{d-2}$ and $(l-a)l^{d-2}$ eliminates the pure powers
with pivots $d-1$ and $1-d$ for $d\ge3$.
Indeed, for either test polynomial $R$ the degree $d+1$ terms
cancel because $R(a,a)=0$. Read the two pure coefficients of
$(\mathcal D_a-\mathcal D_l)R$ by setting $l=0$ and $a=0$ in
turn, taking degree $d$ at infinity. The factor
$1-\mathfrak j$ becomes $a/(a-X)$ and $l/(X+l)$, respectively.
These substitutions kill the degree-$d$ mixed terms and lower
the degree of any remaining $\mathfrak j$ term. They give
$(d-1,0)$ and $(0,1-d)$, respectively, when $d\ge3$.
At $d=2$ the first test gives their sum, leaving $a^2$.
The final change from $1,\mathfrak j,a,l,a\mathfrak j,a^2$ to
$\mathcal V$ is polynomial by the definition of $E_X$.
The only divisors other than units occur at most once at each
descending degree. Thus total degree $d$ costs at most
$v_p((\max(0,d-1))!)$ digits, as in that reduction.

Reduce $(pX)^3$ times the pair of digit multipliers, clearing
the displayed powers of $X$ first. Their homogeneous parts have
valuation at least $d/3-O(1)$ by Proposition~\ref{af:frob}
and \eqref{all:last}. The loss in reduction is at most $d/4$.
Each output is therefore a row of restricted series in $X$.
Let $B(X)$ be the matrix of these two rows.
Both evaluations, before and after reduction, commute with
summation. For the formal moments this follows from the continuity
proved above, since $\Phi_{\eta,X}(\mathcal V)$ has a fixed lower
bound in $X$-order. For first jets this follows from continuity
of evaluation and differentiation of restricted series.

\smallskip\noindent\emph{The two finite columns.}
For an integer $n\ge1$ set $X=n+z$ with $z^2=0$. Use the bracket
\[
 [P]_n=\sum_{0\le a\le l\le n}
 \binom Xa^2\binom Xl\binom{X-a}l
 \binom{X+l-a}{l-a}\,P,\qquad
 \mathfrak j=\frac X{X+l-a}.
\]
Here $[\mathcal V]_n$ means evaluation entry by entry.
Write $V(y;a,l)$ for the binomial weight in the bracket with
$y=X$, and $Z_n=[1]_n$, $Z_0=1$. Increasing $a$ and $l$
separately gives the respective weight ratios
\[
 \frac{(y-a)(y-a-l)(1-\mathfrak j)}{(a+1)^2},\qquad
 \frac{(y-l)(y-a-l)(y+l-a+1)}{(l+1)^2(l-a+1)}.
\]
Hence the brackets of $\mathcal D_a P,\mathcal D_l P$ telescope.
The flux on the diagonal vanishes by $1-\mathfrak j=0$,
and at $a=0$ by $a^2=0$. At $l=n$ the outgoing flux contains
$(y-n)(y-a-n)V(y;a,n)$, zero through degree one since
$\binom{y-a}n$ supplies a zero if $a>0$. In particular terms
with $a+l>n$ must be retained until after differentiation.

The weight ratio for a downward translation is
\[
 \varphi_y=\frac{V(y-1;a,l)}{V(y;a,l)}
   =\frac{(y-a)(y-l)(y-a-l)}{y^3}\mathfrak j.
\]
It carries the bracket at $n$ to the one at $n-1$, with the
multiplier evaluated at its specified arguments. Indeed the
extra line $l=n$ in $V(y-1;a,l)$ has two vanishing binomials
for $a<n$ and a vanishing squared binomial for $a=n$.
Thus $[\varphi_y]_n=Z_{n-1}$. Clearing $y+l-a$ and expanding gives
\[
 3y^3(\varphi_y-E_y(a))=
 \mathcal D_a(-5y+2a-2)+\mathcal D_l(2y-2a).
\]
This proves $[E_y]_n=Z_{n-1}$. To identify $Z_n$, put
\[
 C(y,a)=Q(y-1)+9(y-1)^3-36a(y-1)^2-18a^2
\]
and use the following second certificate.
\begin{align*}
 f={}&-12a^2(y-l)-6ay(-4ly+7l+y^2-5y)\\
 &-6ly^2(4y-5)+y^3(5y-18),\\
 g={}&6a^2(-2l+5y-2)+6a(-4ly^2+7ly-2l+7y^3-12y^2+4y)\\
 &+6ly(4y^2-5y+2)-2y^2(13y^2-15y+6).
\end{align*}
After multiplication by $y+l-a$ ordinary polynomial expansion gives
\[
 \mathcal D_a f+\mathcal D_l g=y^3(y^3-C(y,a)\varphi_y).
\]
For $n\ge2$, write $C=Q(y-1)+27(y-1)^3 E_{y-1}$ and translate.
The bracket yields $y^3 Z_n=Q(y-1)Z_{n-1}+27(y-1)^3Z_{n-2}$.
Directly $Z_1=3+6z$. These initial conditions and the recurrence
prove $(Z_n,Z_{n-1})^{\mathsf t}=X_n(z)$.

Splitting the two indices into quotients and digits now gives
\[
  B(X)[\mathcal V]_n=(pX)^3X_{pn}(pz).
\]
Indeed the two weight ratios are exactly the block products in
$\mathcal P$. If $a=l$ and $i>j$ the factor $1-\mathfrak j$
removes the excluded term. If $l=n$ and $j>0$ the numerator
contains $p(X-l)$ and $p(X-a-l)$, so the same boundary test
applies. The insertion $E_{pX}(pa+i)$ is regular in this jet ring.

These weight identities are valid also where the original
weight vanishes. For fixed indices one first multiplies through
by the weight, proves equality at all sufficiently large integers
$X$ by factorial cancellation, and uses density and continuity
after clearing the factor $X+l-a$. At $X=n$ that factor is
nonzero, so evaluation of both jets is legitimate.

\smallskip\noindent\emph{Separation of the six coordinates.}
We prove that a restricted row killing all these first jets
is zero. This will also rule out poles in the reduced matrix.
Use $n=p^h m$, $X=p^h(m+p^b u)$, where
$b=\lfloor\log_p m\rfloor$ and $u^2=0$.
All six entries are integral in $u$.
Indeed absorb $a/X,l/X$ into binomials, absorb $\mathfrak j$
into the last binomial by decreasing its upper argument by one,
and use the translated binomial sum for the adjacent entry.
Each first derivative then has integral coefficients by Vandermonde
and $\binom{p^{h+b}u}j=(-1)^{j-1}p^{h+b}u/j$ for
$1\le j\le n<p^{h+b+1}$.
The last coordinate is $(-1)^{n-1}(X-n)/n$. To see this, the
second difference on $1$ is $-(X-a)(l+(a-X)\mathfrak j)$.
At each fixed $a<n$ the sum vanishes after division by $X-a$.
The term $a=l=n$ gives the stated result by expanding
$\binom{X-n}n$ to first order.

At $u=0$, Lucas reduction preserves the entries for
$1,\mathfrak j,a/X,l/X$ when $n$ is multiplied by $p$.
For $a/X$ a second factor $\binom na$ remains, and for $l/X$
the factor $\binom{n-a}l$ forces divisibility of $l$ by $p$
once $a$ is divisible by $p$. The adjacent entry acquires the
factor $\chi$ at each step. Indeed the first coordinate gives
$A(pn)\equiv A(n)$, and the recurrence for the next $p-1$
terms gives $A(pn+r)\equiv A(n)A(r)$ for $0\le r<p$,
where $A(n)=U_n(0)$. Only the diagonal contributes at $p-1$
by Lucas on the last binomial, giving
\[
 A(p-1)\equiv\sum_{a=0}^{(p-1)/2}\binom{2a}a
 \equiv (1-4)^{(p-1)/2}\equiv\chi\pmod p.
\]
At height zero the five scalar columns for $m=1,2,3,4,5$ have
absolute determinant $3096=72\cdot43$ on the first five entries,
by direct substitution. Replacing $5$ by $6$ gives $97200$,
so use that choice at $43$. Append the coefficient of $u$ for
$m=1$, whose last entry is one. This yields an integral matrix
with unit determinant at every height.

If a nonzero restricted row annihilated all the jets, divide it
by its order of vanishing in $X$ to obtain a row $b_0+X b_1(X)$
with $b_0\ne0$. This division is legal since $X$ is invertible
in each jet ring. At the six tests above, its difference from
$b_0$ tends to zero in both coefficients of $u$. The bounded
inverse of the test matrix forces $b_0=0$, a contradiction.

The same test proves that $\widetilde B=B/(pX)^3$ has restricted
entries. Otherwise some row of $B$ has order $k<3$. Divide it
by $X^k$. Its pairing with the jets is the corresponding entry
of $p^3 X^{3-k} X_{pn}(pz)$, which tends to zero in both
coefficients by integrality at height $h+1$. This contradicts
the same bounded-inverse argument. For later use the two scalar
columns at $n=p^h,2p^h$ reduce to
\[
 (X_{p^h}(0),X_{2p^h}(0))\equiv
 \begin{pmatrix}3&27\\ \chi^h&3\chi^h\end{pmatrix}\pmod p .
\]
Their determinant is a unit. The same argument on these two
columns proves uniqueness of a restricted two-column matrix
giving the prescribed scalar values.

\smallskip\noindent\emph{Elimination of the four auxiliary columns.}
To read the coefficient of $\mathfrak j$ alone, send
$P+\mathfrak j Q'$ to $Q'|_{a=y,l=0}$, with $y=X$ throughout.
The relation $(l-a+y)\mathfrak j=y$ and the two differences
lie in the kernel, by the factors $y-a$ and $l^2$, respectively.
The other five representatives also lie in the kernel.
In $\mathcal P$ the term $\mathfrak j$ occurs only for $i>j$,
and then the product has a factor $p(y-a)$ since $i>0$.
After clearing $(py)^3$ this evaluation is continuous on the
restricted series. Thus the third column of $\widetilde B$ is zero.

For $n\ge2$ we have
\begin{align*}
 [a(1-\varphi_y)]_n&=(2/3-3y/2)Z_{n-1}+(5y/18)Z_n,\\
 [l(1+\varphi_y)]_n&=(y-2/3)Z_{n-1}+(5y/9)Z_n .
\end{align*}
To check each identity, write $Z_{n-1}=[\varphi_y]_n$, subtract
the right side inside the bracket and multiply by $y^3$.
The two resulting multipliers are
$\mathcal D_a f_i+\mathcal D_l g_i$ in order, with
\begin{align*}
 f_1&=-(12al-12ay-12ly+25y^2)/18,&
 g_1&=(6al-15ay-6ly+11y^2)/9,\\
 f_2&=(6al-6ay-15ly+11y^2)/9,&
 g_2&=-2(3al-3ay-3ly+7y^2)/9.
\end{align*}
Again this is ordinary expansion after clearing $y+l-a$.
Write $R_n,S_n,H_n$ for the last three entries of
$[\mathcal V]_n$, and set
$Y_n=(X_n(z)^{\mathsf t},R_n,S_n,H_n)^{\mathsf t}$. Translating
the preceding formulas at $n+1$ gives
\begin{align*}
 R_{n+1}&=\frac{y}{y+1}R_n+
  \left(\frac{2}{3(y+1)}-\frac32\right)Z_n+\frac5{18}Z_{n+1},\\
 S_{n+1}&=-\frac{y}{y+1}S_n+
  \left(1-\frac{2}{3(y+1)}\right)Z_n+\frac59 Z_{n+1},\\
 H_{n+1}&=-\frac{y}{y+1}H_n .
\end{align*}
The last line uses the explicit first jet of $H_n$ above.
Thus $Y_{n+1}=M(y)Y_n$ with
\[
 M(y)=\begin{pmatrix}L(y)&0\\ *&
        \frac{y}{y+1}\operatorname{diag}(1,-1,-1)\end{pmatrix},
 \qquad L^{[p]}(y)=L(py+p-1)\cdots L(py).
\]
Let $B_*$ denote $\widetilde B$ without its third column.
Advancing $B_*(y)Y_n=X_{pn}(pz)$ by one input step gives
\[
 B_*(y+1)M(y)=L^{[p]}(y)B_*(y).
\]
Indeed, clear the finitely many polynomial denominators and
insert a zero column in position three. The difference kills
all six-coordinate jets and so vanishes identically.

For each of the last three columns $D$ of $B_*$ define $V_0(y)=D(y)/y$.
The corresponding sign $\varepsilon=1,-1,-1$ gives
$V_0(y+1)=\varepsilon L^{[p]}(y)V_0(y)$. The possible singularity
of $V_0$ is a simple pole at zero. The second column of
$L^{[p]}(y)$ is $O(y^3)$ and its first column at zero is
$X_p(0)\ne0$. As the left side is regular there, the first entry
of $V_0$ is regular, with value $d$, say. Evaluation at zero
and induction now give
$V_0(n)=d\varepsilon^n X_{pn}(0)$ for all $n\ge1$.
Boundedness along $n=p^h$ excludes the remaining possible pole.
If $d\ne0$, the two sequences $V_0(p^{2h})/d$ and $V_0(2p^{2h})/d$
converge to the same vector. Their reductions are linearly
independent by the two scalar columns at height $2h+1$.
Consequently $d=0$, and density gives $D=0$.

\smallskip\noindent\emph{Normalization in the original coordinates.}
We now have $\widetilde B=(T\ \ 0_{2\times4})$ and the scalar
and shift identities of \eqref{q:prior}. In the first multiplier
$\mathcal P(1)$ the factor $(pX)^3$ can be omitted from the
outset. In its reduction the coefficient of $E_y$ arises only
from $a^2=(y^3-4ay^2-3y^3E_y)/2$. Hence $T_{12}=O(y^3)$.
The shift at zero applied to $(1,0)^{\mathsf t}$ gives
$X_p(0)=T_{11}(0)X_p(0)$, so $T_{11}(0)=1$. At $y=-1$
the bottom row of $L^{[p]}(y)$ is regular since it omits the
last step. Clear $(y+1)^3$ in the shift and take its bottom
right entry at $-1$. This gives $cT_{21}(0)=0$.
Thus $T(0)=\operatorname{diag}(1,\rho)$. The scalar columns
at $p^h$ and continuity show $\rho\equiv\chi\bmod p$ by taking
the quotient of their unit lower entries at successive heights.

The determinants of $L(y)$ and $L^{[p]}(y)$ are respectively
$c$ and $c^p$ times $(y/(y+1))^3$. Since $a_c(y+1)=c^{p-1}a_c(y)$,
the ratio $\det T/a_c$ is one-periodic and equals $\rho$
by continuity. Direct multiplication and reversal of the
$p$ factors give
\[
 J_c L(-1-y)J_c^{-1}=cL(y)^{-1},\qquad
 J_c L^{[p]}(-1-y)J_c^{-1}=c^p L^{[p]}(y)^{-1}.
\]
The shift at $-1-y$ now shows that
$\rho^{-1}a_c(y)J_cT(-y)J_c^{-1}$ satisfies the same shift
as $T$. Its value at zero is $\operatorname{diag}(1,\rho^{-1})$,
so it acts correctly on the initial column and by induction on
all the scalar columns. Uniqueness gives equality with $T$.
It follows that $\rho^2=1$, hence $\rho=\chi$. This proves
reflection and completes \eqref{q:prior}. Finally apply the
two formal moment functionals to the reduced rows and divide
by $(pX)^3$ in the Laurent field. The moment identity follows.
\end{proof}

\subsection{Comparison with the transfer}
Two verifications are needed at this point. A comparison for
arbitrary polynomial moments identifies the digit operation after
transport. Specializing to the two moments that give adjacent
terms then identifies the actual recurrence matrix. Only this
second identification permits us to use its determinant to fix
the remaining scalar.

\begin{proof}[Proof of Theorem~\ref{all:main}]
For any polynomial $P$ as in Section~\ref{all:bridge},
the comparison of digit operators gives
\begin{equation}\label{all:key}
 \lambda(X)\Phi_{\eta,pX}(P)
       =\frac1p\,\Phi_{\eta^p,X}\big(\mathcal P(P)\big),
\end{equation}
where in the left member the coefficients of $P$ are held fixed.

First extend \eqref{af:localidentity} from its annulus.
Both sides are Coleman columns horizontal for $d-pX\mathcal N$
on a common strict neighborhood at each finite truncation.
Their difference vanishes in degree zero. If the lower
coefficients vanish, its next coefficient has zero differential,
so is a Coleman constant. Its annular expansion is zero by
Lemma~\ref{af:scalar}, forcing the constant to vanish. Induction
proves the required equality after continuation.
Apply the row for $P^\sharp$ at parameter $pX$
and use \eqref{af:digit} before specialization to the curve.
This is legitimate for any state on the curve because the differentiated
identities are identities of rows, by flatness and the fundamental
matrix in Proposition~\ref{af:frob}. On the $(i,j)$ term,
differentiation replaces $P(a,l)$ by $P(pa+i,pl+j)$.
After inclusion of the scalar weight in \eqref{all:mom},
that term is the form
\[
 L_{j-i}(t)\,W_X(s)
   \big(H_{ij}(X,a,l)P(pa+i,pl+j)\big)^\sharp
   F_{\eta^p}(s)\,d\log t .
\]
Only the component $r=0$ contributes by the exactness just proved.
Use \eqref{all:change} with $d\log t=p^{-1}d\log s$ and apply
\eqref{all:last}. Integration by parts moves $\vartheta$ from
the weight to $-\vartheta$ on the differentiated solution,
which means multiplication by $l-a$. The remaining weight for
$d<0$ represents $1-\mathfrak j$. These operations give precisely
\eqref{all:key}.

Now use $P=1,E_{pX}(a)$ in that order and apply
Lemma~\ref{all:bridgelemma} to the right sides.
Multiplying \eqref{all:key} by $pX$ and using \eqref{all:two}
gives
\[
 T(X)K_{\eta^p}(X)=\lambda(X)K_\eta(pX),\qquad
 T(X)\mathcal K(X)P_p=\lambda(X)\mathcal K(pX).
\]
The two columns at zero have determinant
$2(\xi-\xi^{-1})\ne0$. By \eqref{q:prior},
$\det T(X)=\chi\exp(X\log(c^{p-1}))$.
Taking determinants now gives the square of the factor in
\eqref{all:boxed}. Its sign follows from Lemma~\ref{af:scalar}.
This proves the formula without any scalar left to determine.

Each word of length $m$ in \eqref{all:words} has weight $m$.
Products add weights. Inverting a series with invertible algebraic
constant and extracting the indicated square root preserve this
grading, by the coefficient recursions for the inverse and square.
Multiplication by $p^{-m}$ to pass to $[z^m]T(z/p)$ has weight
zero. Finally $c^{p-1}=3^{3(p-1)}$ and
$(1-\xi^2)(1-\xi^{-2})=3$, so even the logarithm may be taken
from sixth roots of unity. The depth claim follows term by term.
All words whose first letter is zero vanish from the formula by
$\Omega_0N_0^{-1}N_0-\Omega_0=0$.
\end{proof}

\begin{corollary}\label{all:height}
For every positive integer $h$ put
$T^{(h)}(X)=T(p^{h-1}X)\cdots T(X)$. Then
\[
 T^{(h)}(X)=
 \left(\exp\left(X\frac{p^h-1}{p-1}\log(c^{p-1})\right)
         \frac{\det\mathcal K(X)}{\det\mathcal K(p^hX)}
 \right)^{1/2}
 \mathcal K(p^hX)P_p^h\,\mathcal K(X)^{-1}.
\]
The same weight and depth bounds hold independently of $h$.
\end{corollary}
\begin{proof}
The intervening matrices cancel in pairs and the scalar factors
telescope. Their constant terms fix the sign of the square root.
In each degree only the algebraic factors $p^h$, the parity of
the permutation, and the indicated geometric sum have changed.
\end{proof}
\section{The two products for cyclotomic Coleman values}
\label{qm:sec}

We justify the colored series product directly on a surface.
In particular the argument applies when a leading singularity occurs
once. We work with Frobenius-invariant Coleman paths. An identity of
complex numbers would not by itself imply the required identity for
these paths.

Let $p\ge5$, let $N$ be prime to $p$, and work over a finite
unramified extension containing $\mu_N$. We will need $N=3$.
A letter is $(k,c)$ with $k\ge1$ and $c\in\mu_N$.
For a word $a=((k_i,c_i))_{i=1}^d$ write
\[
 L_a(z)=\sum_{0<n_1<\cdots<n_d}
           z^{n_d}\prod_{i=1}^d c_i^{n_i}n_i^{-k_i}.
\]
The series is used only at $|z|_p<1$. Set $L_\varnothing=1$.
Let $Z(a)$ denote the constant term of the Coleman continuation at
$z=1$ in $1-z$ and $\log(1-z)$, with $\log p=0$. A nonempty
word is admissible if its last letter differs from $e=(1,1)$.
Write $a*b$ for the formal sum of interleavings of the two lists,
permitting an entry from each list to occupy the same slot. Such a
slot contains $(k+k',cc')$. Every interleaving is counted, including
ones giving the same word. Extend $Z$ by linearity.

\begin{theorem}\label{qm:shuffle}
For admissible $a,b$ one has
\[
 Z(a)Z(b)=Z(a*b),\qquad Z(a*e)=0.
\]
The same constants obey the integral shuffle product, including at
$e$. In the convention with the outermost form written first, put
$\lambda_i=\prod_{j=i}^d c_j$, $\alpha=dz/z$ and
$\beta_c=c\,dz/(1-cz)$. The form word for $a$ is
\[
 \alpha^{k_d-1}\beta_{\lambda_d}\,
 \alpha^{k_{d-1}-1}\beta_{\lambda_{d-1}}\cdots
 \alpha^{k_1-1}\beta_{\lambda_1}.
\]
Thus the inverse conversion uses consecutive quotients of colors.
\end{theorem}

\begin{proof}
Differentiating the last summation index either decreases $k_d$
by one against $dz/z$, or deletes the last letter against
$\beta_{c_d}$, multiplying the preceding color by $c_d$ when
there is a preceding letter. This proves the form convention,
including the zero constants at $z=0$. The product rule and induction
give integral shuffle. Taking tangential constants preserves products
because only nonnegative powers of the parameter and its logarithm
occur. In particular $Z(e)=0$. When $a$ is admissible, the outermost
form is regular at one. Integrating a power series with logarithms
against a regular form shows that the degree-zero part in $1-z$
is a constant, with no logarithm.

\smallskip
\noindent\emph{Two variable functions.}
For $i<d$ let $H_{a,i}(x,y)$ be the same series as $L_a$ with
$z^{n_d}$ replaced by $x^{n_i}y^{n_d}$. Also use $L_a(y)$ and
$L_a(xy)$, the latter representing coincident marked indices.
The surface is the complement in $(\mathbb P^1)^2$ of the coordinate
zeros and poles and the divisors
$x=c$, $y=c$, $xy=c$ for $c\in\mu_N$.
Blow up all points $(c,c')\in\mu_N^2$ and the two corners
$(0,\infty),(\infty,0)$ in the compactification.
At a point $(c,c')$ the three tangent directions are the two
axes and $c'\,dx+c\,dy=0$. At either corner the curves through
it have distinct slopes indexed by $\mu_N$ besides the two axes.
These remain distinct modulo $p$. This gives a smooth model with
relative normal crossings.

We use the normal-bundle continuation of Besser and Furusho
\cite[Remark 2.3, Proposition 3.6, Theorem 4.1 and Propositions
4.4--4.5]{BF}.
Their Sections~5--6 treat the uncolored specializations. In local parameters
this procedure retains degree zero in the normal parameter and
keeps its logarithm as the logarithm of the normal coordinate.
It commutes with differentiation using the induced logarithmic
forms. At a crossing, restriction in both parameters agrees in
either order when the same local parameters are used. We give the
specializations for the colored functions explicitly.

For the $y$ differential of $H_{a,i}$ the last-index rule just
proved applies. If the final letter is deleted and $i=d-1$,
the remaining function is evaluated at $xy$. For the $x$
differential, $k_i>1$ gives the function with $k_i$ lowered,
against $dx/x$. If $k_i=1$, write $c=c_i$. The differential is
\[
 \frac{c\,dx}{1-cx}H_{-}
      -\frac{dx}{x(1-cx)}H_{+}.
\]
Here both functions delete position $i$ and pass its color and the
$x$ marker to its previous or next neighbor respectively. Before
the first index the neighbor is $n_0=0$, so the marker and color
are simply discarded. Passing the marker to the final index gives
argument $xy$. The formula follows from the finite geometric sum
over $n_{i-1}<n_i<n_{i+1}$. These are logarithmic forms on the stated model, since each
is a linear combination of logarithmic derivatives of rational
functions with divisor supported on the boundary.

\smallskip\noindent\emph{Flatness of the marked system.}
For a fixed bound on weight collect the functions above, their
versions with $x,y$ exchanged, and the constant $1$. Their equations
are strictly triangular in weight and hence unipotent. We check
flatness as a matrix identity, before analytic continuation.
The one-variable equations have zero curvature, also after
pullback by $xy$. For two distinct markers with $i<d-1$, the
two differentiations commute termwise. Deleting the respective
letters does not remove the other marked position, and if both
pass their colors to the same neighbor the multiplications
commute. If $i=d-1$ and at least one of the two indices exceeds
one, that index is lowered against $dx/x$ or $dy/y$. The same
component of $d\log(xy)$ occurs if the other differentiation
first brings the markers together. This gives the same two
orders of differentiation.

The remaining pair has both indices one, of colors $c,b$ in
order. Both mixed derivatives multiply the same shorter function,
in which the two letters are removed and $cb$ and the marker
$xy$ pass to the preceding position, or to the constant $1$ if
none remains. The respective coefficients agree by
\[
 \frac{b}{1-by}\frac{cb\,y}{1-cbxy}
 =\frac{c}{1-cx}\frac{b}{1-by}
       -\frac{1}{x(1-cx)}\frac{cb\,x}{1-cbxy}.
\]
This proves integrability. The convergent series give a
horizontal germ at $(0,0)$ with tangential vector $1$ on the
empty word and zero elsewhere. The logarithmic connection
therefore supplies algebraic Coleman functions by the
tangential transport of \cite[Theorem~4.1]{BF}.
The germ is uniquely specified by this vector. In increasing
weight each successive primitive is determined up to its
constant, and the series have the prescribed constants.

\smallskip
\noindent\emph{The first two divisors.}
For any nonempty word the restriction of each of the three functions
to the normal bundle of $y=0$ vanishes. Indeed, by induction all
terms of its differential having a nonempty lower word restrict to
zero. A term with empty lower word can occur only for a single
letter of index one, and the corresponding forms $\beta_c(y)$ or
$\beta_c(xy)$ restrict to zero. The restriction is therefore
constant. At the crossing with $x=0$ that constant is zero by
the series. On the strict transform
of $x=1$, with normal parameter $1-x$, all three restrictions equal
$L_a(y)$ for every word, without admissibility assumptions.
Indeed their $y$ differentials there coincide by induction on
weight, including the coincident case by the chain rule.
Their differences are independent of $y$ for fixed normal coordinate.
The functions vanish at the crossing with $y=0$ as polynomials in
the normal logarithms. This removes the possible functions of the
normal coordinate as well.

\smallskip
\noindent\emph{The exceptional divisor over $(1,1)$.}
Near its intersection with the strict transform of $x=1$ take
\[
 h=1-y,\qquad s=(1-x)/(1-y).
\]
The exceptional divisor is $h=0$, the strict transform is $s=0$,
and $1-xy=h(1+s-sh)$. If $a$ is admissible, the restrictions
of $L_a(y)$ and $L_a(xy)$ to the exceptional normal bundle are
both $Z(a)$ by the absence of a degree-zero logarithm.
We prove the same statement for every $H_{a,i}$ with admissible
last letter, by induction on weight. Its $y$ differential contributes
zero on this normal bundle because the last-index form is regular
at $y=1$. The same holds for the $x$ differential unless the
marked internal letter is $e$. In that case its singular part is
\[
 -d\log(1-x)(H_- - H_+).
\]
The shortened functions restrict to the same constant by induction.
Indeed they have identical remaining colors, and the final letter
is still admissible. Thus the restricted differential is zero.
The constant is fixed at $s=0$ by the preceding divisor, giving
$Z(a)$. Here changing $1-x$ to $s$ at fixed $h$ does not change
the restriction on $x=1$, which was independent of the normal
coordinate.

One additional case suffices. Append $e$ to an admissible word
$a$ of length $d$ and mark position $d$ with $x$. Then
\[
 H_{ae,d}(x,y)-L_{ae}(y)
\]
restricts to zero on the exceptional normal bundle. Its $x$
differential restricts to zero by admissibility of $a$. The $y$
differential is $-d\log(1-y)(L_a(xy)-L_a(y))$ and also restricts
to zero. The constant is again zero at $s=0$. In particular the
singular function itself restricts to
$-Z(a)\log\bar h+Z(ae)$, with $\bar h$ the normal coordinate.

\smallskip
\noindent\emph{Products.}
Order the two index lists in $L_a(x)L_b(y)$ retaining
equalities. This gives the stated interleavings with the two
original final indices marked by $x,y$, and a coincident
marker when the final indices agree. Interchange $x,y$ in the
definition of $H$ when the $y$ marker comes first.

We verify the resulting product identity on the continued
functions. Write $\mathcal R(a,b)$ for this sum with markers.
If the last index of $a$ exceeds one, differentiating in $x$
lowers that index against $dx/x$, also at a merged position.
For last index one of color $c$, fix an interleaving after
deleting this last letter of $a$. All positions after the new
last position of $a$ belong only to $b$. The removed letter
can go into any intervening gap or merge with one of these
positions. For a gap before such a position the differential is
$\beta_c(x)H_--(dx/x+\beta_c(x))H_+$. The merge at that next
position contributes $(dx/x)H_+$, since its merged index exceeds
one. In the following gap the left contribution is
$\beta_c(x)H_+$, canceling the remainder. The final gap has
only a left contribution. Thus only the first left contribution
survives, passing $c$ and the $x$ marker to the preceding
letter of $a$, or discarding them if $a$ has become empty.
This is the last-index differentiation of the first factor.
The same argument in $y$ treats the other factor. Induction on
total weight now shows that the difference between the product
and $\mathcal R(a,b)$ has zero differential. Its constant at
$(0,0)$ is zero by the original convergent series. This argument
uses the whole marked system before taking boundary values.

For admissible words the resulting functions all specialize to
constants on the exceptional normal bundle. If $b=e$, the only
nonadmissible result occurs when its single index strictly exceeds
all indices of $a$. It is exactly the additional case above.
Take $s=1$, $\bar h=1$ on that bundle, a permitted point since
$2$ is a unit. The left side specializes to $Z(a)Z(b)$ or zero,
respectively. The right side gives the asserted sums. This
argument never uses convergence of the defining series on the
unit circle.
\end{proof}

For comparison with a residue alphabet, take $\rho$ primitive of
order $N$. A letter $j$ for $d\log(z-\rho^j)$ represents
$-\beta_{\rho^{-j}}$. A form word with $d$ such letters thus
acquires $(-1)^d$. Read successive nonzero-pole letters
$j_1,\ldots,j_d$ from the outside in and put $j_0=0$.
The corresponding colors in descending summation order are
$\rho^{-(j_i-j_{i-1})}$. A merge decreases the number of these
letters by one, so each merge carries a minus sign when expressed
in that residue alphabet.
\section{A fixed alphabet of level three}\label{q:three}
We now reduce the four finite poles of Section~\ref{all:sec}
to a single choice of forms at all weights. This also makes the
rational computation small enough to certify.

\subsection{Changing the endpoint parameters}

For either $\eta=\xi,\xi^{-1}$ take
\[
 u=\frac{1-t/\eta}{1-\eta t},\qquad r=\eta^2.
\]
In order, $t=\eta,0,1,\infty,\eta^{-1}$ maps to
$u=0,1,r,r^{-1},\infty$. In the new coordinate write
$\theta_\star=du/u$, $\theta_j=du/(u-r^j)$ for $0\le j\le2$.
A logarithmic differential with residues summing to zero is
specified on the projective line by its finite residues.
Write $R=(1,-2,-2,3)$ and $S=2(0,1,1,-1)$. With $N_i$ as above, put
\[
 M_\star=e_4R,\quad M_0=N_0,\quad
 M_1=N_1=
 \begin{pmatrix}
 -1&0&0&0\\ -1&1&1&-1\\ -1&1&1&-1\\-2&3&3&-3
 \end{pmatrix},\quad M_2=-M_0-M_1-2M_\star .
\]
Thus $\mathcal N=\sum M_j\theta_j$ with $j\in\{\star,0,1,2\}$.
Divide the first and second entries of $K_\eta$ by $3$ and
$(1-2\eta)/3$, respectively. The two normalized first-letter
rows in the new coordinate are
\begin{equation}\label{q:letters}
\begin{array}{c|rrrr}
 j&\star&0&1&2\\\hline
 f_j&R&0&S&-S-2R\\
 g_j&R&0&0&0
\end{array}
\end{equation}
Here $g_j$ is a row and is unrelated to the factorial logarithm.
To check the table, put $L_0=\Omega_0N_0^{-1}$. Then $L_0 e_4=(3,1/3)^{\mathsf t}$,
$\Omega_\eta$ has first row zero and second row $2\eta R/3$,
and $L_0N_1-\Omega_1$ has rows $3S,0$.
At $t=0$ the first-letter matrix vanishes.
The residue at infinity is the negative sum of the four finite
residues. These computations give every entry of \eqref{q:letters}.

For $\eta=\xi$ set $f(0)=g(0)=1$ and, for $n\ge1$, define
\begin{equation}\label{q:fg}
 [X^n]\binom{f(X)}{g(X)}
 =\sum_{j_1,\ldots,j_n}
  \binom{f_{j_1}}{g_{j_1}}M_{j_2}\cdots M_{j_n} e_4
                   I(j_1\cdots j_n).
\end{equation}
The vertical concatenation on the right is a two-row matrix.
Let $\bar f,\bar g$ denote the same sums with every word replaced
by its bar. This is a change of roots, also when both roots
belong to $\Q_p$. We do not require it to be a field automorphism.

\begin{lemma}[Tangent factors]\label{q:tangent}
With $s_\xi=1-2\xi$ one has
\[
 \mathcal K(X)=e^{\ell X}
 \begin{pmatrix}
 3f(X)&3\bar f(X)\\ s_\xi g(X)/3&-s_\xi\bar g(X)/3
 \end{pmatrix}.
\]
\end{lemma}
\begin{proof}
At the initial point $q/u\to3\eta$, since
$q=-(t-\eta)(t-\eta^{-1})/t$ and $(\eta-\eta^{-1})^2=-3$.
The original condition $\log q=0$ corresponds to
$\log u=-\log3$. At the final point the form of the first
letter has no residue at $u=1$ by \eqref{q:letters}.
All shorter primitives have only powers of logarithms times
analytic functions there. Multiplication by a regular outer
form and integration therefore give a constant with no logarithm
in degree zero. The final tangent has no effect.
At the initial point, composition of paths inserts a suffix of
$k$ stars weighted by $(\log3)^k/k!$. This follows directly by
solving the local equation on the tangent in the variable
$\log u$, or successively integrating that constant differential.
For a nonempty remaining prefix the suffix multiplies the coefficient
by $3^k$ since $M_\star e_4=3e_4$. For an empty prefix it has
the same effect since $Re_4=3$ and the normalized constant is one.
The correction is therefore exactly $e^{3X\log3}$. This factor
cancels in the determinant normalization. Interchanging the
two choices of $\eta$ exchanges the labels $1,2$ and changes
the sign of $s_\xi$, as asserted.
\end{proof}

\subsection{The normalized matrix and the height parameter}
Put $F=(f+\bar f)/2$, $D=(f-\bar f)/2$,
$G=(g+\bar g)/2$ and $E=(g-\bar g)/2$, and define
\[
 C=e^{-\ell X}\mathcal K(X)\mathcal K(0)^{-1}
 =\begin{pmatrix} F&9D/s_\xi\\s_\xi E/9&G\end{pmatrix},
 \qquad
 U(X)=
 \operatorname{diag}(e^{\ell X/2},e^{-\ell X/2})
 \frac{C(X)}{\sqrt{\det C(X)}} .
\]
Thus $U(0)=1_2$ and $\det U=1$. Write
$J_h=\operatorname{diag}(1,\chi^h)$ and $V(x)=\operatorname{diag}(1,e^{\ell x})$.
Since $\mathcal K(0)P_p^h\mathcal K(0)^{-1}=J_h$,
Corollary~\ref{all:height} becomes
\begin{equation}\label{q:gauge}
 {\quad T^{(h)}(X)=V(p^h X)U(p^h X)J_h U(X)^{-1}V(X)^{-1}.\quad}
\end{equation}
This is just matrix multiplication, with $V(x)$ absorbing the
scalar $e^{\ell x/2}$ and the inverse diagonal in $U$.
In particular a product of $h$ matrices requires only two
evaluations of the same formal matrix. Also
$I(1)+I(2)=\log((1-\rho)(1-\rho^{-1}))=\log3$.
This expresses $\ell$ with the same alphabet. All products of
iterated integrals are shuffles, so each coefficient of order
$m$ is a sum of words of exactly $m$ letters. The same holds for
inversion and square roots by coefficient comparison in the
identities defining those operations, since the constants are
invertible. This proves Theorem~\ref{q:all}.

More explicitly, with $Y=p^h$ and $\epsilon=\chi^h$, every
entry in degree $m$ is of the form
\[
  \sum_{j=0}^m Y^j (u_{m,j}+\epsilon v_{m,j}).
\]
Here $u_{m,j}$ and $v_{m,j}$ are the corresponding entries of
$[X^j](VU)\,e_i e_i^{\mathsf t}\,[X^{m-j}](U^{-1}V^{-1})$,
with $i=1,2$, respectively, using the two standard columns in
dimension two. This gives uniform control of the dependence on
height. Multiplying transfer matrices at successively scaled
arguments describes the pure tower of indices $n,pn,\ldots,p^h n$.

\begin{remark}[Effective depth filtration]
Words ending in $\star$ in \eqref{q:fg} have tangential meaning.
To remove them shuffle the single letter $\star$ against the
word with its last star deleted. Its value is zero since
$I(\star)=0$. If there are $k$ trailing stars, exactly $k$
insertions return the original word. All others have fewer
trailing stars. Dividing by $k$ terminates the procedure and
preserves the number of nonstar letters. Equivalently one may
take the alternating sum of shuffles of the prefix with $j$
trailing stars removed against $\star^j$, for $0\le j\le k$.
A term with $b>0$ final stars cancels by
$\sum_i(-1)^i\binom bi=0$, counting the ways those final stars
could have come from either string. For a word consisting only
of stars its value is zero in positive degree.
No initial $0$ is created because the initial row for $0$
vanishes. Thus after regularization the words are admissible
in the notation of Section~\ref{qm:sec}. In a computer
implementation the row and matrices in \eqref{q:fg} can be
multiplied in the truncated polynomial ring in a variable $v$,
multiplying the contribution of each nonstar by $v$.
Discarding powers above $v^d$ retains the terms of the displayed
expression of depth at most $d$, also under determinant,
inversion and products. Relations among values can mix depths.
The resulting filtration concerns the expression. It need
not be a canonical splitting of numerical periods.
The program \texttt{transfer\_words.py} implements \eqref{q:fg}
and the height formula, keeping the two off-diagonal algebraic
factors outside the rational word dictionaries.
\end{remark}
\section{Rational reduction through weight five and in weight seven}
\label{q:cert}

The comparison has supplied periods in a specified basis. To read the first coefficients in the recurrence we must now reduce the resulting combinations of words. We describe the relations before using them to evaluate the two entries.

\subsection{The equations in the word space}

All products in this section can be performed before period
evaluation. Let $\mathscr W_m$ be the rational vector space on
the words of length $m$ that do not begin with $0$ or end in
$\star$. Take the empty word as the basis at $m=0$. Write
$\pi_\pm(w)=(w\pm\bar w)/2$, extend $I$ linearly, and write
$w\shuffle v$ for the sum of the order-preserving shuffles with
multiplicity. We use the following null relations.

\begin{enumerate}[label=\textup{(\roman*)}]
\item At weight one use $(1)-(2)$. Indeed
$I(1)-I(2)$ is the logarithm of a root of unity.
\item Subtract the series product from the integral shuffle for
two admissible words, or for $(0)$ and one admissible word.
To encode the series labels, read from the left and replace a run
of $k-1$ stars followed by $j$ by $(k,j-j_{\rm old}\bmod3)$,
starting with $j_{\rm old}=0$ and then setting $j_{\rm old}=j$.
Use descending indices. Interleave these lists, adding both entries
at a tie, reducing the second modulo three and using a factor
$-1$ for each tie. Recover the $j$'s by cumulative addition.
The sign follows from the last paragraph of Section~\ref{qm:sec}.
In the extra product with $(0)$ the only potentially inadmissible
leading term is the same in the two expansions and cancels.
Theorem~\ref{qm:shuffle} proves that the row evaluates to zero.
\item Use $\star^{m-1}0$ for positive even $m$, since its value
is $-\operatorname{Li}_m(1)=0$. For each admissible word $w$
on $\{\star,0\}$ also use
\[
 w-3^{\#\star(w)}\sum_{v} v,
\]
where every $0$ is independently replaced by $0,1,2$ in the sum.
This is pullback by $u\mapsto u^3$. The star acquires a factor
three and $d\log(u^3-1)$ splits into the other three forms.
There is no tangent correction for an admissible word. At zero
the innermost form is regular, and at one the outermost is regular.
\item Multiply any lower null relation by a complementary
admissible word using shuffle. Applying either $\pi_+$ or $\pi_-$
preserves a null relation here. Indeed the barred relation is
obtained by repeating its proof with the inverse cube root.
This does not assume a conjugation acting on numerical values.
\end{enumerate}

\begin{lemma}[The certified reductions]\label{q:reductions}
In the notation of Section~\ref{q:three} put
$H(X)=\log F(X)-\log G(X)$.
Then
\begin{align}
 H(X)&=-\ell X-\tfrac83\operatorname{Li}_3(1)X^3
         -\tfrac49\operatorname{Li}_5(1)X^5+O(X^6),\label{q:H}\\
 [X^7]H&=-\tfrac{802}{243}\operatorname{Li}_7(1),\label{q:H7}\\
 D(X)&=D_4X^4+(D_5-\ell D_4)X^5+O(X^6).\label{q:D}
\end{align}
\end{lemma}

\begin{proof}
We give a finite rational proof with certificates in the accompanying
archive. We describe all data needed to reconstruct their equations.
Use \eqref{q:fg} with formal words in place of $I$ and eliminate
trailing stars by the shuffle procedure after \eqref{q:gauge}.
Obtain $F,G$ by $\pi_+$ and $D$ by $\pi_-$ on the respective
rows. From \eqref{q:letters} the linear terms before projection
are $-2(1)-4(2)$ in $f$ and zero in $g$. Thus $[X]F=-\ell$,
$[X]G=0$. To compute the logarithm of either series $P$ with
constant one, use
\[
 L_n(P)=P_n-\sum_{j=1}^{n-1}\frac{j}{n}
                  L_j(P)\shuffle P_{n-j}.
\]
This is the identity $P'=P(\log P)'$. At weights $m=2,3,4,5,7$
the even target is
\begin{equation}\label{q:target}
 L_m(F)-L_m(G)-b_m\,\star^{m-1}0,\qquad
 (b_2,b_3,b_4,b_5,b_7)=(0,8/3,0,4/9,802/243).
\end{equation}
The sign uses $I(\star^{m-1}0)=-\operatorname{Li}_m(1)$.
The odd targets are $[X^m]D$ at $1,2,3$, $[X^4]D-D_4$
at four and $[X^5]D+3((1)+(2))\shuffle [X^4]D-D_5$ at five,
using $\pi_-$ instead of $I^-$ in the two definitions.

Here are the exact verification instructions. Order the alphabet
by $\star,0,1,2$ and use lexicographic order at each length.
All indices in the files start at zero. Construct an ordered list
$\mathcal R_m$ at each weight. At one use (i). At $m>1$ use
(ii) for lengths $j,m-j$ in increasing order
$1\le j\le\lfloor m/2\rfloor$, looping over the first word and
then the second. Append $(0)$ to the list of possible first words
when $j=1$. At equal lengths skip pairs with first word larger,
except when that first word is $(0)$. Then append the even
single-value relation if applicable and the distribution rows
of (iii) in word order. Call this initial segment $\mathcal R_m^0$.
Finally append the rows of (iv) in order of lower weight,
nonzero row of the full lower list, and complementary word.
Keep repetitions. Use the empty word at weight zero.

For $m\le5$, an entry $[i,c_i]$ under the key $m$ means
$c_i\pi_\pm(\mathcal R_m[i])$. The even file is
\texttt{certificate.json}, the odd file is
\texttt{odd\_certificate.json}. The seventh-order file
\texttt{certificate7.json} uses $[[j,i,k],c_i]$ for
\[
 c_i\pi_+\big(\mathcal R_j^0[i]\shuffle
                      \mathscr W_{7-j}[k]\big),
\]
where the last brackets index the ordered basis.
Subtract the indicated terms from the target in the free vector
space. The following are the counts using full words before any
identification with their bars. The last columns give the sizes
of the supports after subtraction.
\begin{center}
\begin{tabular}{crrr rrr}
\toprule
&\multicolumn{3}{c}{Even projection}&\multicolumn{3}{c}{Odd projection}\\
$m$&support&rows&remainder&support&rows&remainder\\
\midrule
1&0&0&0&2&1&0\\
2&8&4&0&8&3&0\\
3&35&16&0&32&14&0\\
4&136&68&0&138&66&0\\
5&565&283&0&564&276&0\\
7&9181&4586&0&\multicolumn{3}{c}{not used}\\
\bottomrule
\end{tabular}
\end{center}

For clarity, at weight seven the numbers of rows taken at initial
weights one through seven are $1138,193,6,8,2,3,3236$.
After identifying bars in the even projection there are $4624$
coordinates. The common denominator of the projected equation
has $2874$ bits. Multiplying by twice that denominator suffices
also for the expanded check. Both checks are integer equalities.

The scripts \texttt{independent.py} and \texttt{weight7.py}
perform the full check with the Python standard library.
The first uses the ordinary expansion
$\sum_{k\ge1}(-1)^{k-1}(P-1)^k/k$ through weight five,
and the second uses the logarithmic recursion. They enumerate
shuffles by subsets and series products by two increasing injections
whose images cover a common ordered set. A second implementation
uses the unsimplified residue matrices $\Omega_i,N_i$,
recursion on first letters, and one coordinate for each bar orbit.
It operates on exact rational numbers with FLINT.
For a vector of the specified parity, the map sending a word
and its bar to a common representative with the appropriate signs
is injective on that parity space. At an odd fixed word its
coefficient must vanish. Thus both procedures test the stated
identities. Selection of possible rows by modular elimination
plays no role in these checks. Since each subtracted row has
zero evaluation, \eqref{q:H}--\eqref{q:D} follow.
\end{proof}

\section{Evaluation of the original row}\label{q:values}
The preceding reductions were made in a space of words. It remains
to combine the two columns and the determinant in
\eqref{all:boxed}, and finally to replace $X$ by $z/p$.
The order of these operations matters for interpretation.
In the off-diagonal entry the linear term of a scalar factor
multiplies a term of degree four. This is how a logarithm of an
algebraic number enters a quintic coefficient.

\begin{theorem}[The seventh coefficient]\label{q:seventh}
In addition to Theorem~\ref{q:pair}, one has
\[
 {\displaystyle A_7=-\frac{401}{243}
                 L_p(7,\omega_p^{-6}).}
\]
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{q:pair} and \ref{q:seventh}]
Write
$U=\left(\begin{smallmatrix}u&v\\ w&d\end{smallmatrix}\right)$
in \eqref{q:gauge}. Its upper right entry is $O(X^4)$ by
\eqref{q:D}. Thus $B(z)=O(z^4)$ by that formula with $h=1$.
Reflection from Lemma~\ref{all:bridgelemma} reads
\[
 T(X)=\chi e^{(p-1)\ell X}J_cT(-X)J_c^{-1},
 \qquad J_c=\begin{pmatrix}0&1\\1/c&0\end{pmatrix}.
\]
Combining reflection and \eqref{q:gauge} gives
\[
 T_{21}(X)=\chi e^{(p-1)\ell X}B(-pX)/c
  =e^{p\ell X}(w(pX)d(X)-\chi d(pX)w(X))=O(X^4).
\]
If $w$ started in degree $1\le j<4$ its leading coefficient
would be multiplied by $p^j-\chi\ne0$. Since $w(0)=0$,
this proves $w=O(X^4)$ and hence $E=O(X^4)$.

Consequently $\det C=FG+O(X^8)$, $ud=1+O(X^8)$ and
\[
 \log u(X)=\tfrac12(\ell X+H(X))+O(X^8).
\]
The first diagonal entry of \eqref{q:gauge} at $X=z/p$ is
$u(z)d(z/p)-\chi v(z)w(z/p)$. It follows that
\begin{equation}\label{q:diagonal}
 \log A(z)=\tfrac12\big(\ell(1-p^{-1})z+H(z)-H(z/p)\big)+O(z^8).
\end{equation}
In degrees $3,5,7$ the coefficients of $\log A$ equal those
of $A$ since the linear, quadratic and quartic terms vanish.
Applying \eqref{q:H} and \eqref{q:H7} gives
$-\frac12 b_m(1-p^{-m})\operatorname{Li}_m(1)$
in each of those three degrees. This yields all the asserted
diagonal evaluations. In particular the Euler factor acts on the
entire period in each degree. No power of $p$ has been discarded.

For the upper right entry, the linear terms of $F,G$ imply
$e^{\ell X/2}/\sqrt{\det C}=1+\ell X+O(X^2)$. Hence
\[
 v(X)=\frac9{s_\xi}\big(D_4X^4+D_5X^5\big)+O(X^6),
 \qquad u(X)=1+O(X^3).
\]
The exact upper right entry is
\[
 B(z)=e^{-\ell z/p}
       \big(\chi v(z)u(z/p)-u(z)v(z/p)\big).
\]
The two displayed coefficients are \eqref{q:beta}, including
the contribution $-\ell\delta_p/p$ from the rightmost diagonal
factor. The proof applies to $p=5,7$ as an identity over the
field, even when separate summands have negative valuation.
\end{proof}

\begin{corollary}[The first nonlinear corrections]\label{q:nonlinear}
One has
\[
 A_6=\tfrac12 A_3^2,\qquad
 A_8=A_3\alpha-\frac{\delta_p^2}{54}.
\]
\end{corollary}
\begin{proof}
Reflection and the determinant in \eqref{q:prior} give
$A(z)A(-z)-B(z)B(-z)/c=1$. In degree six the left side
has coefficient $2A_6-A_3^2$. In degree eight it has coefficient
$2A_8-2A_3\alpha-\delta_p^2/c$. Substitute $c=-27$.
\end{proof}

\subsection{The comparison with the previous moment inversion}

The unit moments of the triangular source in \cite[section on the rational source]{VII} have the normalization
\[
 M_k=\lim_{h\to\infty}\chi^{hk}
 \sum_{\substack{1\le a<p^h\\ p\nmid a}}\psi(a)a^{-k}
 =\begin{cases}
 (1-3^{1-k})\mathfrak l_{p,k}/2& k>1\text{ odd},\\
 (3/2)L_p(k,\psi\omega_p^{1-k})& k>1\text{ even}.
 \end{cases}
\]
Here is a direct proof of this normalization. For $q=p^h$
put $r=\psi(q)=\chi^h$ and write
$P_q(T)=\sum_{0\le a<q}\psi(a)T^a$. Periodicity gives
\[
 P_q(T)=\frac{T-T^2-T^q C_r(T)}{1-T^3},\qquad
 C_1(T)=1-T,\qquad C_{-1}(T)=-1+T^2.
\]
Indeed the numerator subtracts the shifted tail of the full
periodic series. In each fixed degree in $t$, along heights of
fixed $r$, $P_q(e^t)$ tends to $B(e^t)+rA(e^t)$ where
\[
 B(T)=\frac32\frac{T-T^2}{1-T^3},\qquad
 A(T)=\frac12\left(\frac3{T^3-1}-\frac1{T-1}\right).
\]
This follows by replacing $e^{qt}$ by one in the limit. The
denominator has a simple zero, so only one additional Taylor
coefficient is required. The function $B(e^t)$ is even and
$A(e^t)+1/2$ is odd. The generating function for the unit sum
is $P_q(e^t)-\chi P_{q/p}(e^{pt})$.

Now fix $k>1$ and a positive integer $n$ of the same parity.
Taking the $n$th derivative at zero, multiplying by $r^k$,
and using the Bernoulli generating functions gives
\[
 \lim_{h\to\infty}\chi^{hk}
   \sum_{\substack{1\le a<p^h\\p\nmid a}}\psi(a)a^n=
 \begin{cases}
 (1-p^n)(3^{n+1}-1)B_{n+1}/(2(n+1)),&n\text{ odd},\\
 -3(1-\chi p^n)B_{n+1,\psi}/(2(n+1)),&n\text{ even}.
 \end{cases}
\]
The right side is independent of $r$, so the limit holds through
all heights. Take $n=(p-1)p^L-k>0$. On every unit,
$a^n\equiv a^{-k}\bmod p^{L+1}$, uniformly in $h$. This
congruence proves existence of the inverse-power limit and
allows passage to it as $L\to\infty$. The interpolation formula
at $-n$ gives the two branches in the displayed normalization,
since $3^{n+1}\to3^{1-k}$ and $-n\to k$. This argument uses
no assertion about the independence of their special values.

In particular $M_5=40\mathfrak l_{p,5}/81$ and
$M_7=364\mathfrak l_{p,7}/729$. We obtain the identities
\begin{equation}\label{q:moment}
 A_3=-3M_3,\qquad \delta_p=9\chi M_4,\qquad
 {20\alpha+9M_5=0},\qquad
 364 A_7+1203 M_7=0.
\end{equation}
For completeness we derive the twisted identity directly from
the words, recovering the evaluation of \cite{II}. Write
\[
 \mathcal L(z)=\operatorname{Li}_4(z)-p^{-4}\operatorname{Li}_4(z^p).
\]
For $z=\rho,\rho^{-1}$ we have
\[
 \mathcal L(z)=\lim_{h\to\infty}
  \frac{\sum_{1\le a<q,\ p\nmid a} z^a a^{-4}}{1-z^q}.
\]
Here is justification at the boundary of the series disc. For
$|z|_p<1$ the series for $\mathcal L$ keeps precisely the unit
indices. Splitting them as $b+pj$ gives
\[
 \sum_{b=1}^{p-1}\frac{z^b}{b^4}
 \sum_{k\ge0}\binom{-4}{k}(p/b)^k
 \left.\left(w\frac d{dw}\right)^k\frac1{1-w}\right|_{w=z^p}.
\]
The rational functions being differentiated have integral
coefficients in $w,(1-w)^{-1}$ and degree growing linearly
with $k$. Thus the series extends overconvergently off the
residue class of one on the bounded chart, and agrees with
the Coleman function there by continuation. At
$|z|_p=|1-z|_p=1$ it suffices modulo $p^h$ to keep $k<h$.
The finite quotient in the limit formula repeats the unit
coefficients periodically with period $q$, so its expansion
at zero agrees with this truncation modulo $p^h$. Clearing
powers of $1-z^p$ and $1-z^q$ gives a polynomial congruence,
hence the same precision at both roots.

Now $\rho-\rho^{-1}=-s_\xi$, and checking $a,q$ modulo three gives
\[
 \frac{\rho^a}{1-\rho^q}-\frac{\rho^{-a}}{1-\rho^{-q}}
 =-\frac{s_\xi}{3}\big(\psi(a)+\psi(q-a)\big).
\]
Changing $a$ to $q-a$ in the second sum changes the inverse
fourth power by a multiple of $p^h$. Thus
$\mathcal L(\rho)-\mathcal L(\rho^{-1})=-2s_\xi M_4/3$.
The left side is $(1-\chi p^{-4})$ times the difference of
the two ordinary Coleman values, whereas $D_4$ is $-3/2$
times that difference by the outermost-first convention.
Equation~\eqref{q:beta} yields $\delta_p=9\chi M_4$.
The finite comparison of \cite{VII} for the first quintic
coefficient is thus satisfied at every precision. In particular
the formula for $5\alpha$ at $p=5$ follows by multiplication
of the field identity. There is no division in a residue field
by a vanishing integer.

\begin{corollary}[A height law for the diagonal]\label{q:heights}
Let $h\ge1$ and use $[X^m]$ before rescaling the argument.
For $m=3,5,7$,
\[
 [X^m]T^{(h)}_{11}(X)=
 \frac{p^{hm}-1}{1-p^{-m}} A_m.
\]
In the upper right entry the fourth and fifth coefficients are
\[
 \frac9{s_\xi}(\chi^h p^{4h}-1)D_4,\qquad
 \frac9{s_\xi}\big((\chi^h p^{5h}-1)D_5
                   -\ell(\chi^h p^{4h}-1)D_4\big).
\]
\end{corollary}
\begin{proof}
Use \eqref{q:gauge}. Up to order seven the diagonal is
$u(p^hX)/u(X)$, since the two off-diagonal series each begin
at order at least four. Its logarithm in the three indicated
degrees has coefficients $(p^{hm}-1)[X^m]\log u(X)$.
Use the same argument as in \eqref{q:diagonal} and then
the exact formula for $v$ through order five.
\end{proof}
\section{Two series for every coefficient and a test at weight nine}
\label{q:nine}

The two diagonal evaluations at weights five and seven suggest
testing a single untwisted $L$-value also at the next odd order.
An identity valid in all degrees separates the contribution of the
other column before this test.

\begin{proposition}\label{q:two}
With $H=\log(F/G)$ as above, set $r=9D/(s_\xi F)$. The series
$\ell X+H(X)$ is odd. For $u,v$ as in the proof of
Theorem~\ref{q:seventh}, one has
\[
 u(X)=\frac{\exp((\ell X+H(X))/2)}
              {\sqrt{1-r(X)r(-X)/c}},\qquad v(X)=r(X)u(X).
\]
For $Y=p^h$, $\epsilon=\chi^h$, the original upper row at height
$h$ is exactly
\begin{align}
 T^{(h)}_{11}(X)
   &=u(YX)u(-X)\big(1-\epsilon\,r(YX)r(-X)/c\big),\label{q:cross}\\
 T^{(h)}_{12}(X)
   &=e^{-\ell X}u(YX)u(X)\big(\epsilon r(YX)-r(X)\big).
       \label{q:crossB}
\end{align}
\end{proposition}
\begin{proof}
Put $\widetilde T(X)=V(pX)^{-1}T(X)V(X)$.
Conjugation by $J_c$ exchanges the two diagonal entries of any
diagonal matrix. Therefore the reflection identity is
$\widetilde T(X)=\chi J_c\widetilde T(-X)J_c^{-1}$.
By \eqref{q:gauge},
$\widetilde T(X)=U(pX)J_1U(X)^{-1}$.
The solution $U$ with $U(0)=1_2$ is unique. Indeed if $U'$ is a
second such solution, $W=U^{-1}U'$ satisfies
$W(pX)=J_1W(X)J_1^{-1}$. Each positive-degree coefficient is
zero, since an entry of degree $j>0$ would have to be multiplied
both by $p^j$ and by a sign. As $J_cJ_1J_c^{-1}=\chi J_1$,
$J_cU(-X)J_c^{-1}$ is another solution with constant term $1_2$.
Hence $d(X)=u(-X)$ and $w(X)=v(-X)/c$.

By definition of $U$, $v/u=r$ and $u/d=e^{\ell X} F/G$.
Taking logarithms proves oddness. The determinant gives
$u(X)u(-X)(1-r(X)r(-X)/c)=1$. Solving for $u$ with constant
one and substituting into \eqref{q:gauge} proves the formulas.
In particular both inputs $H,r$ come from the finite words
\eqref{q:fg}. Neither is fitted to observed values of $T$.
\end{proof}

\subsection{What the two quintic entries contribute at the next odd order}

Put $v_j=[X^j]v(X)$ and define
\[
 Z_p=A_9-A_3^3/6,\qquad
 Z_p^\circ=Z_p-\frac{\chi(p-1)}{27p^5}\,v_4v_5,\qquad
 v_4=\frac{\delta_p}{\chi-p^{-4}},\quad
 v_5=\frac{\beta+\ell\delta_p/p}{\chi-p^{-5}} .
\]
Then
\begin{equation}\label{q:nineidentity}
 Z_p=[z^9]\log A(z),\qquad
 Z_p^\circ=\tfrac12(1-p^{-9})[X^9]H(X).
\end{equation}
In fact $A_6=A_3^2/2$ gives the first formula by the logarithm
series. For the second, use \eqref{q:cross} at $h=1$, $X=z/p$.
In $\log u$ the square-root term is even. Since $u=1+O(X^3)$
and $v=O(X^4)$, $r_4=v_4$ and $r_5=v_5$ in coefficient notation.
The coefficient of degree nine in $r(z)r(-z/p)$ is
$(p^{-4}-p^{-5})v_4v_5$. Its square starts in degree sixteen.
Multiplying by $-\chi/c$ gives exactly the subtracted term.

\begin{theorem}[A bounded-height exclusion]\label{q:exclude}
Let $\mathcal P=\{11,13,17,19,23,29,31,37,41,43\}$.
For either choice $W_p=Z_p$ or $W_p=Z_p^\circ$, there are no
integers $a,b$ with $b\ne0$ and
$\max(|a|,|b|)\le10^{250}$ such that
\[
 bW_p=aL_p(9,\omega_p^{-8})\qquad\text{for every }p\in\mathcal P .
\]
In particular neither choice admits a uniform formula of that
specific size with a single rational multiplier.
\end{theorem}
\begin{proof}
This is a finite calculation with the recurrence, independent
of the word reduction. The complete verification is
\texttt{ninth.py} and the integer data are in \texttt{ninth.log}.
The precision argument in Section~\ref{q:checks} computes all
coefficients through order nine to precision $p^{41}$.
For these primes the coefficients through order nine are
integral. Indeed the bound for the unscaled degree $j$ in
\cite{II} is $\min_{k\ge j}(k-v_p(k!))$. For $j\le9$ and $p\ge11$
the terms $k<p$ have no loss and for $k\ge p$ the lower
bound $k-(k-1)/(p-1)$ is at least $p-1$.
For $\ell$ sum the first $42$ terms in
$3\log(1+(3^{p-1}-1))/(p-1)$. The tail terms have valuations
at least $k-v_p(k)\ge42$ for $k\ge43$. Division by $p$ in $v_5$
can lose one digit. The factors $(\chi-p^{-i})^{-1}$ gain
$i$ digits, so the entire correction is known modulo $p^{40}$.

Compute $\mathfrak l_{p,9}$ as $B(8)/(8p)$ in the notation of
Section~\ref{q:repro}, with $B(8)$ computed modulo $p^{41}$.
The following first digits, in the order of increasing primes,
also check invertibility.
\begin{center}
\begin{tabular}{c|rrrrrrrrrr}
$p$&11&13&17&19&23&29&31&37&41&43\\\hline
$\mathfrak l_{p,9}\bmod p$&10&9&9&12&21&24&30&32&10&17
\end{tabular}
\end{center}
For each of the two choices form the least residue $R$ modulo
$M=\prod_{p\in\mathcal P}p^{40}$ satisfying
$R\equiv W_p/\mathfrak l_{p,9}\bmod p^{40}$. This is done
successively, adding to a current residue $R_0$ of modulus $M_0$
the quantity $M_0((R_p-R_0)M_0^{-1}\bmod p^{40})$.
Any hypothetical pair $(a,b)$ belongs to the rank-two lattice
generated by $(M,0),(R,1)$, even if $b$ is not a unit.

For each residue start with these two vectors, place the shorter
one first, and subtract an integer multiple of the first from the
second by rounding their scalar product divided by the first
squared length to the nearest integer. Repeat until the columns
$x,y$ satisfy
\[
 \|x\|^2\le\|y\|^2,\quad 2|\langle x,y\rangle|\le\|x\|^2.
\]
The verification checks the congruence of both vectors and the
absolute determinant $M$, so they generate the full lattice.
Every nonzero integral combination $i x+j y$ has squared norm at
least $(i^2-|ij|+j^2)\|x\|^2\ge\|x\|^2$.
In both runs the exact integer comparison gives
$\|x\|^2>2\cdot10^{500}$, which excludes every pair in the stated
box. The computation uses neither real approximations to $p$-adic
values nor an independence conjecture.
\end{proof}

This excludes only the stated bounded-height ansatz. In particular
it gives no exclusion for unrestricted rational multipliers,
combinations of several branches or products of lower-weight
periods. The finite formula for $H_9$ follows from \eqref{q:fg}
and the logarithm recursion regardless of this test.
\subsection{What can be read at an arbitrary digit word}

The finite expression in Theorem~\ref{q:all} is centered at zero.
We describe its use at nonzero indices without assuming that a
translation preserves weight. For an integer $d\ge0$ set
$L^{[d]}(x)=L(x+d-1)\cdots L(x)$, with empty product $1_2$.
Iterating \eqref{q:prior} first in the ordinary index and then in
the height gives
\[
 L^{[p^h n]}(p^h x) T^{(h)}(x)=
       T^{(h)}(n+x)L^{[n]}(x),\qquad n\ge0.
\]
For the second iteration, apply the one-step identity at
$(pn,px)$ and multiply by the identity at $(n,x)$.
This proves the formula by induction. In particular for
$0\le d<p^h$ and integer $n\ge1$,
\[
 X_{p^hn+d}(0)= L^{[d]}(p^h n)T^{(h)}(n)X_n(0).
\]
Thus appending a string of $h$ digits, including leading zeros,
requires only this transfer and an explicitly rational product.

There is an effective interpretation even when the individual
period matrices are treated solely as formal series. We give
two cutoffs to distinguish what follows directly from our
comparison from the stronger estimate used in the numerical
checks. In the proof of Lemma~\ref{all:bridgelemma}, degree $d$
before reduction in the cleared multipliers has valuation at
least $d/3$, since each degree-$e$ term of the additional
polynomial $(pX)^3 E_{pX}(pa+i)$ has valuation at least $e$.
Mixed elimination preserves the total degree bound. At each
descending degree in $a,l$ the pure-power elimination can add
at most one to total degree, since it uses a test polynomial of
degree one higher than in mixed elimination. The final change
using $a^2$ adds at most one more. The resulting degree in $X$
is at most $2d+1$, with valuation at least $d/12$ after reduction.
Dividing by $(pX)^3$ gives $v_p([X^j]T)\ge j/24-3$. Hence
$j<24(b+3h)$ is a sufficient truncation for $T^{(h)}$ modulo
$p^b$, directly from the comparison.

For the shorter cutoff of the computations, use the
coefficient bound of \cite[Section~2]{II}, namely
$v_p([X^j]T)\ge3j/4$ entrywise. A product of scaled copies
has the same bound, since the indices sum to $j$ and the scales
are integral. Thus, for $x\in\Z_p$, to evaluate the transfer
to absolute precision $p^b$ it suffices to retain $j<4b/3$.
If a subsequent rational matrix has entries of valuation at least
$-e$ for $e\ge0$, replace $b$ by $b+e$. In particular one may
take $e=3\sum_{k=1}^d v_p(p^hn+k)$ in the displayed digit formula.
The same reasoning applies to translated Taylor coefficients
since binomial coefficients in the translation are integers.
These estimates apply after assembling a coefficient. Intermediate
period expressions may require extra precision. We make no
assertion about evaluating $U$ and $U^{-1}$ separately on the
closed unit disc.

\section{Code and reproducibility}\label{q:repro}
The computational supplement \cite{aperyCode} is identified by
DOI \nolinkurl{10.5281/zenodo.25640293}. All paths below are relative
to the extracted archive. We used Python 3.12 with assertions enabled.
The top-level manifest records the SHA-256 digest of each distributed
file. The archived output is in \nolinkurl{logs/} and in the individual
calculation directories. The commands below use a working copy.

\paragraph{From the recurrence to the geometry.}
Run \texttt{python}~\nolinkurl{revision/geometry_viii.py} with SymPy
to check the polynomial certificates, the finite jets, the
curvature and symmetry of the Appell system, the residues and
the identity for adjacent markers. In \nolinkurl{software/VIII/}
the two programs \nolinkurl{verify7.py} and \nolinkurl{weight7.py}
evaluate the weight-seven reduction in different representations.
The checks use the supplied relation data. They do not test
independence of the resulting periods.

\paragraph{A separate device calculation.}
The file \nolinkurl{revision/gpu/moments.txt}
records the device output. Run \texttt{python moments.py --offline}
in its directory to compare each entry with an integer block sum. For $2\le j\le18$ the quantity tested modulo
$p^h$ is
\[
 \psi(p)^{hj}\!
 \sum_{\substack{1\le a<p^h\\p\nmid a}}\psi(a)a^{-j}.
\]
The kernel \nolinkurl{moments.cu} sums over units directly.
The host writes $a=b+p(s+3i)$ with $1\le b<p$ and $0\le s<3$,
expands at $b+ps$ through order $h-1$ and computes the power
sums of $i$ by telescoping. Higher terms are multiples of $p^h$.
For $h=3,4,5,6,7,8,10,12$ the upper prime bounds are respectively
$307,131,53,29,17,11,7,5$, starting at five. All $2\,108$ entries
in the $124$ pairs agreed. This test isolates the finite moment
normalization from Coleman continuation.

The word identities are equalities over a number field. Computations at individual primes also test the normalization relating those identities to recurrence coefficients.

\subsection{Two different kinds of verification}
The finite word equalities in Lemma~\ref{q:reductions} are part
of the proof. The files \texttt{independent.py} and
\texttt{weight7.py} check the three JSON certificates without
a numerical period input. Running \texttt{certify.py},
\texttt{offdiag.py} and \texttt{verify7.py} uses the second
implementation. The independent symbolic checks in
\texttt{bridge\_checks.py} concern flatness, residues, polynomial
identities and the six test columns. None of these programs
proves analytic continuation or the comparison with the original
transfer. Those arguments are given in the preceding sections.

As a separate test, the integer kernel \texttt{qmoments.cu}
evaluated the finite sums defining $M_k$ modulo $p^b$, for
$2\le k\le10$. For each $q=p^b$ it uses Euler inversion on
units, multiplies successively and accumulates signed residues
before the final factor $\chi^{bk}$. The bound $q\le10^9$
makes each product smaller than $10^{18}$. Even summing all
terms of one weight before reduction is safe in signed 64-bit
arithmetic since there are fewer than $q$ terms.
The run used an NVIDIA GeForce RTX 3050 6GB Laptop GPU on
ManuPC. The input list and kernel receipts are recorded in
\texttt{gpu.txt}. The host regenerated the primes independently.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$b$&largest prime&prime count&weights per prime&comparisons\\
\midrule
3&211&45&9&405\\
4&97&23&9&207\\
6&19&6&9&54\\
8&7&2&9&18\\
10&5&1&9&9\\
\midrule
&&77&&693\\
\bottomrule
\end{tabular}
\end{center}
All $693$ residues agree with the independent expansion of the
unit Volkenborn averages into Bernoulli numbers, including the
conductor-three shifts for even weights, in \texttt{moments\_check.py}
and \texttt{verify.py}. Briefly, for $j\ge1$, put
$B(j)=p\int_{\Z_p^\times}x^{-j}\,dx$ using Volkenborn averaging.
Expanding on $x=r+pt$, $1\le r<p$, gives
\[
 B(j)=\sum_{k\ge0}\binom{-j}{k}p^k B_k
                  \sum_{r=1}^{p-1} r^{-j-k},
\]
where $B_1=-1/2$. Since $v_p(B_k)\ge-1$, terms $k>b$
can be discarded modulo $p^b$. For a shifted argument $a/3$
choose $s\in[0,p-1]$ with $y=a/3+s\in p\Z_p$.
For the function $x^{-j}$ extended by zero off the units, the
shift by $y$ uses $\sum_k\binom{-j}{k}y^k B(j+k)$.
Moving back by $s$ adds $pj\sum_{r=1}^s(y-r)^{-j-1}$ by the
Volkenborn translation identity. This identity follows by
subtracting two defining finite averages, leaving the difference
quotient of the endpoint values. \cite{VII} gives the resulting
twisted evaluation. Guard digits account for division by $pj$.

\subsection{Checking the transfer independently}\label{q:checks}
For the recurrence at the beginning of the paper, let
$b_n$ have the initial data $(0,27)$ in place of $(1,3)$.
The row at a positive integer $n$ is
\[
 (1,0)T(n)=\frac{n^3}{(-27)^n}
 (a_{pn}b_{n-1}-\chi p^3 b_{pn}a_{n-1},\
           \chi p^3 b_{pn}a_n-a_{pn}b_n).
\]
Indeed the second initial column propagated from $x=0$ starts
at degree three with $(b_n,b_{n-1})^{\mathsf t}$ for $n\ge1$.
Use the shift with $T_{12}=O(X^4)$ and
$T_{22}(0)=\chi$, then invert the matrix of the two columns,
whose determinant is $(-27)^n/n^3$ by the recurrence.
The cubic cancellation used here follows from \eqref{q:D}
and the normalized gauge as in Section~\ref{q:values}.

To test order $m$ to precision $p^b$, interpolate at
$1,\ldots,d+1$, $d=\lceil4(b+m)/3\rceil$.
The remainder of a monomial modulo the monic node polynomial
is integral. Thus the omitted coefficients vanish to precision
$p^{b+m}$ by the same bound as above. Divide by $p^m$ at the end.
The recurrence for $f_n=(n!)^3a_n$ has integer multipliers
$Q(n)$ and $27n^6$, and likewise for $(n!)^3b_n$.
With $N=p(d+1)$ and $s=v_p(N!)$, the implementation propagates
the integers modulo $p^{b+m+v_p(d!)+6s}$. Dividing out the
factorials costs at most $3s$ digits, and multiplying by a second
column can lose at most $3s$ more. The node denominators divide
$d!$. This justifies the working precision.

The cubic, quartic and first quintic comparisons passed in all
$77$ jobs. Additional recurrence tests at the twelve primes
from $5$ through $43$ checked the scaled fifth and seventh
relations and the two nonlinear corrections at precision $p^{30}$.
The fifth identity at $p=5$ requires the indicated scaling.
The GPU experiment checks the moment side. It does not evaluate
the depth-two Coleman integrals for $\beta$. The latter reduction
uses the separate rational certificate.

\subsection{Limits of the result}
The quintic calculation answers the original question in two
different forms. The coefficient of the current term reduces to
one $L$-value. The coefficient of the preceding term retains the
quartic period through the correction $-(\ell/p)\delta_p$ in
\eqref{q:beta}. This contribution would be lost if the comparison
were made only up to a scalar.

For the triangular row at $p\ge5$, Corollary~\ref{all:height}
explains why increasing the height does not enlarge the required
weight or depth at the origin. The intermediate period matrices
cancel. An arbitrary appended digit word also involves a rational
recurrence product, and translation can mix degrees. The result
gives finite expressions with a depth bound. Minimal depth,
independence and a reduction to single values in every odd weight
are further questions. Indeed Corollary~\ref{q:nonlinear} gives
$A_8=A_3\alpha-\delta_p^2/54$, so a period first seen in the
other column enters the diagonal in degree eight.
For the other fourteen rows, \cite{IX} varies the presentation
while preserving the two recurrence coordinates. No claim of
bibliographic priority is made here.

\paragraph{Provenance.}
For related recurrence and moment methods see
\cite{II,VII}. ChatGPT and Codex assisted with the derivations,
writing, software and checks. The manuscript and its finite
certificates are supplied for mathematical review. Human review
and formal verification of the analytic arguments are outstanding.

\raggedright

\clearpage
\section*{Guide to the results}
The normalized matrix supplies coefficients at all orders. The word calculation evaluates particular entries. The finite test at weight nine imposes a bound on the proposed rational factor.

The first table locates the principal arguments for the introductory statements. The second groups all numbered theorems, propositions, lemmas and corollaries in the development by the question they address. Each number links to the statement. The order within a group follows the text.

\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.60\linewidth}@{}}
\toprule
Introduction & Main arguments\\\midrule
Theorem A & \ref{all:main}, \ref{qm:shuffle}, \ref{q:tangent}, \ref{q:reductions}\\[3pt]
Theorem B & \ref{all:main}, \ref{all:height}\\[3pt]
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}p{.51\linewidth}p{.43\linewidth}@{}}
\toprule
Part of the argument & Results\\\midrule
Appell comparison and the two normalizations & \ref{af:frob}, \ref{af:scalar}\\[3pt]
The matrix at one step and every height & \ref{all:main}, \ref{all:bridgelemma}, \ref{all:height}\\[3pt]
Tangents and word reduction & \ref{qm:shuffle}, \ref{q:tangent}, \ref{q:reductions}\\[3pt]
Higher coefficients and their height laws & \ref{q:seventh}, \ref{q:nonlinear}, \ref{q:heights}\\[3pt]
A finite exclusion for weight nine & \ref{q:two}, \ref{q:exclude}\\[3pt]
\bottomrule
\end{tabular}
\end{center}

\end{document}